\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Tetris is NP-complete with three rows},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Tetris, NP-completeness, offline Tetris, falling-block puzzles, video games, 3-Partition, rotation systems, few rows, few columns}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\Rd}[1]{\textnormal{\textsf{#1}}}
\newcommand{\pI}{\textsf{I}}
\newcommand{\pO}{\textsf{O}}
\newcommand{\pT}{\textsf{T}}
\newcommand{\pS}{\textsf{S}}
\newcommand{\pZ}{\textsf{Z}}
\newcommand{\pJ}{\textsf{J}}
\newcommand{\pL}{\textsf{L}}
\newcommand{\tp}{\mathrm{top}}
\newcommand{\md}{\mathrm{mid}}
\newcommand{\bt}{\mathrm{bot}}
\newcommand{\cS}{c^*_{\mathrm S}}
\newcommand{\cC}{c^*_{\mathrm C}}
\newcommand{\rS}{r^*_{\mathrm S}}
\newcommand{\rC}{r^*_{\mathrm C}}
\newcommand{\Surv}{\Prob{T-Survive}}
\newcommand{\Clear}{\Prob{T-Clear}}
\newcommand{\ClearAny}{\Prob{T-Clear-Any}}
\newcommand{\ClearPre}{\Prob{T-Clear-Prefix}}

\definecolor{fillc}{gray}{0.62}
\definecolor{cI}{RGB}{170,230,240}
\definecolor{cO}{RGB}{250,235,150}
\definecolor{cT}{RGB}{215,185,240}
\definecolor{cS}{RGB}{185,235,175}
\definecolor{cZ}{RGB}{245,180,180}
\definecolor{cJ}{RGB}{175,200,245}
\definecolor{cL}{RGB}{250,205,160}

\newcommand{\WallsBucketThree}{\fill[fillc] (0,0) rectangle +(1,1) (0,2) rectangle +(1,1) (1,0) rectangle +(1,1) (1,2)
rectangle +(1,1) (2,2) rectangle +(1,1) (3,2) rectangle +(1,1) (4,2) rectangle +(1,1) (5,2) rectangle +(1,1) (9,0)
rectangle +(1,1) (10,0) rectangle +(1,1) (11,0) rectangle +(1,1) (11,1) rectangle +(1,1) (12,0) rectangle +(1,1) (12,1)
rectangle +(1,1) (12,2) rectangle +(1,1);}
\newcommand{\WallsBoardSeven}{\fill[fillc] (1,0) rectangle +(1,1) (2,0) rectangle +(1,1) (2,1) rectangle +(1,1) (2,2)
rectangle +(1,1) (2,3) rectangle +(1,1) (2,4) rectangle +(1,1) (2,5) rectangle +(1,1) (2,10) rectangle +(1,1) (2,11)
rectangle +(1,1) (2,12) rectangle +(1,1) (2,13) rectangle +(1,1) (2,14) rectangle +(1,1) (2,15) rectangle +(1,1) (2,16)
rectangle +(1,1) (2,17) rectangle +(1,1) (2,22) rectangle +(1,1) (2,23) rectangle +(1,1) (2,24) rectangle +(1,1) (2,25)
rectangle +(1,1) (2,26) rectangle +(1,1) (2,27) rectangle +(1,1) (2,32) rectangle +(1,1) (2,33) rectangle +(1,1) (2,34)
rectangle +(1,1) (2,35) rectangle +(1,1) (2,36) rectangle +(1,1) (2,37) rectangle +(1,1) (2,38) rectangle +(1,1) (3,0)
rectangle +(1,1) (3,10) rectangle +(1,1) (3,22) rectangle +(1,1) (3,32) rectangle +(1,1) (3,33) rectangle +(1,1) (3,34)
rectangle +(1,1) (3,35) rectangle +(1,1) (3,36) rectangle +(1,1) (3,37) rectangle +(1,1) (3,38) rectangle +(1,1) (3,39)
rectangle +(1,1) (4,0) rectangle +(1,1) (4,1) rectangle +(1,1) (4,2) rectangle +(1,1) (4,10) rectangle +(1,1) (4,11)
rectangle +(1,1) (4,12) rectangle +(1,1) (4,22) rectangle +(1,1) (4,23) rectangle +(1,1) (4,24) rectangle +(1,1) (4,32)
rectangle +(1,1) (4,33) rectangle +(1,1) (4,34) rectangle +(1,1) (4,35) rectangle +(1,1) (4,36) rectangle +(1,1) (4,37)
rectangle +(1,1) (4,38) rectangle +(1,1) (4,39) rectangle +(1,1) (5,0) rectangle +(1,40);}
\newcommand{\WallsBucketSeven}{\fill[fillc] (1,0) rectangle +(1,1) (2,0) rectangle +(1,1) (2,1) rectangle +(1,1) (2,2)
rectangle +(1,1) (2,3) rectangle +(1,1) (2,4) rectangle +(1,1) (2,5) rectangle +(1,1) (2,10) rectangle +(1,1) (3,0)
rectangle +(1,1) (3,10) rectangle +(1,1) (4,0) rectangle +(1,1) (4,1) rectangle +(1,1) (4,2) rectangle +(1,1) (4,10)
rectangle +(1,1) (5,0) rectangle +(1,11);}

\title{Tetris is NP-complete with three rows}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 2, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24771414}{DOI 10.5281/zenodo.24771414}}}

\begin{document}
\maketitle

\begin{abstract}
Asif, Coulombe, Demaine, Demaine, Hesterberg, Lynch and Singhal proved that offline Tetris, with the initial board and the whole piece sequence given in advance, is $\NP$-complete with $8$ columns or $4$ rows and polynomial with at most $2$ columns or $1$ row, leaving the thresholds at $c^*\in[3,8]$ and $r^*\in[2,4]$. We prove that Tetris is $\NP$-complete with three rows. Surviving the sequence and clearing the board are $\NP$-hard on $3$-row boards under every rotation model in which a turn cannot jump between components of the empty space, and $\NP$-complete when, in addition, turns are computable in polynomial time and move the piece by a bounded distance. This covers every member of the class of reasonable rotation models used by Asif et al., the instantaneous and the Tetris rotation models of Breukelaar et al., and the Super Rotation System, and gives $r^*\in\{2,3\}$ for survival and for clearing under each of them. The reduction from 3-Partition exchanges the roles of numbers and bins: each number $a$ becomes a roofed bucket of cross-section two without notches, which only the word $\pJ\,\pO^a\,\pL$ and two $\pT$ pieces fill, and each bin becomes a window $\pJ^3\pO^T\pL^3$ of the sequence, so that counting pieces forces the three buckets opened in a window to take exactly $T$ pieces $\pO$. A lock with an $\pI$-slot open to the top keeps rows from clearing early, and the completeness play turns no piece inside the board.
With computer-assisted steps, we also prove $\NP$-completeness with seven columns under the two rotation models of Breukelaar et al., so $c^*\le7$ for these models; a corridor lemma shows that a piece entering the corridor early cuts off its bottom from the $\pZ$ that must fill it, which needs only that the rotation model never carries a $\pZ$ past a one-cell gap between filled cells. Version~2 adds six columns. Under the same two rotation models, surviving the sequence is $\NP$-complete with six columns, and under the instantaneous model so is clearing the board; so the survival threshold is at most $6$ for both models, and the clearing threshold at most $6$ for the instantaneous model and at most $7$ for the Tetris rotation model. On six columns each bucket is a shaft one cell wide, filled by vertical $\pI$ pieces after an opener $\pO$ that enters from the side, and counting sends every $\pI$ of the windows to a shaft. For survival no row can ever clear: every row below the top has a sealed hole, under a lid held in place by a top-row cell that partial lock out makes uncoverable. For clearing, the holes become an alley under an $\pL$-shaped lock enclosed by filled cells, which only the one $\pL$ of the sequence fits. All constructed boards have no full and no empty row. Three to five columns, clearing with six columns under the Tetris rotation model, six and seven columns for the class of reasonable rotation models and under the Super Rotation System, and other loss rules remain open; two rows are treated in a companion paper.
\end{abstract}

\begin{quote}\small
\textbf{Version 2.} Version~1 of this paper is \href{https://doi.org/10.5281/zenodo.24710591}{doi:10.5281/zenodo.24710591} (November 30, 2026). Version~2 adds Theorems~\ref{thm:six} and~\ref{thm:sixclear} on six columns, with their proofs (Sections~\ref{sec:six} and~\ref{sec:sixclear}) and computer checks (Appendix~\ref{app:checks}); it updates the summary of the thresholds (Corollary~\ref{cor:thresholds} and Table~\ref{tab:bounds}), the introduction, the discussion and the open problems, and cites the companion paper on two rows \cite{pei26b}. Theorems~\ref{thm:rows} and~\ref{thm:cols} and their proofs are unchanged except for cross-references.
\end{quote}

\section{Introduction}\label{sec:intro}

Breukelaar, Demaine, Hohenberger, Hoogeboom, Kosters and Liben-Nowell introduced \emph{offline} Tetris, in which the initial board and the finite sequence of tetrominoes are known in advance and the player may shift and turn the falling piece any number of times before it drops by one row, and proved that several objectives, such as clearing a given number of rows, are $\NP$-complete \cite{bdh04}. Asif, Coulombe, Demaine, Demaine, Hesterberg, Lynch and Singhal (ACD below) asked how small the board can be \cite{acd20}. In \emph{$c$-column Tetris} the board has exactly $c$ columns and any number of rows; in \emph{$r$-row Tetris} it has exactly $r$ rows; the board and the sequence are part of the input. ACD proved that surviving the sequence and clearing the board are $\NP$-complete for $c\ge8$ and for $r\ge4$ \cite[Thms.~4.1, 5.1]{acd20}, and polynomial for $c\le2$ and for $r=1$ \cite[Thm.~3.2, Prop.~3.1]{acd20}. Their Table~1 lists $3$ rows and $3$ to $7$ columns as open \cite[p.~2]{acd20}, and they summarize: ``We proved here that $c^*\in[3,8]$ and $r^*\in[2,4]$'' \cite[\S8, p.~22]{acd20}, where $c^*$ and $r^*$ are the least numbers of columns and rows at which the problems become $\NP$-complete. They conjecture that $r^*=2$.

\paragraph{Results.} We work in ACD's model (Section~\ref{sec:model}). Rotation models are where narrow boards are delicate. ACD, following Breukelaar et al., allow any rotation model in which a turn cannot make the piece \emph{jump} between components of the empty space and a piece other than the $\pI$ cannot \emph{squeeze} through a single-cell choke point \cite[\S2, p.~3]{acd20}. We formalize this class as \Rd{ROT-REAS} and also treat three concrete models: the instantaneous and the Tetris rotation models of Breukelaar et al.\ (\Rd{ROT-INST}, \Rd{ROT-BOX}) and the Super Rotation System (\Rd{ROT-SRS}). \Rd{ROT-INST} is a member of the class; \Rd{ROT-BOX} and \Rd{ROT-SRS} are not (Remark~\ref{rem:nonmembers}). The problems \Surv{} and \Clear{} and two variants are defined in Section~\ref{sec:problems}.

\begin{theorem}[three rows]\label{thm:rows}
Consider $3$-row Tetris in the model of Section~\ref{sec:model}.
\begin{enumerate}[label=(\alph*),nosep]
\item For every rotation model that satisfies the no-jump condition, the problems \Surv, \Clear, \ClearAny{} and \ClearPre{} are $\NP$-hard, already on boards with no full row and no empty row.
\item If the rotation model also satisfies conditions (1)--(4) of Breukelaar et al., its turns are computable in polynomial time, and it has bounded displacement (a legal turn moves the piece by at most a constant number of cells), the four problems are $\NP$-complete. This holds for every member of \Rd{ROT-REAS} and for each of \Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS}.
\end{enumerate}
\end{theorem}

\begin{theorem}[seven columns]\label{thm:cols}
Under \Rd{ROT-INST} and under \Rd{ROT-BOX}, for every $c\ge7$, the problems \Surv, \Clear, \ClearAny{} and \ClearPre{} of $c$-column Tetris are $\NP$-complete, already on boards with no full row and no empty row. Two steps of the proof rest on exhaustive computer enumerations, described in Appendix~\ref{app:checks}: the corridor lemma (Lemma~\ref{lem:corridor}) and a count of the tilings of a $16$-cell region (Lemma~\ref{lem:top}).
\end{theorem}

\begin{theorem}[six columns, survival]\label{thm:six}
Under \Rd{ROT-INST} and under \Rd{ROT-BOX}, for every $c\ge6$, the problem \Surv{} of $c$-column Tetris is $\NP$-complete, already on boards with no full row and no empty row.
\end{theorem}

\begin{theorem}[six columns, clearing]\label{thm:sixclear}
Under \Rd{ROT-INST}, for every $c\ge6$, the problems \Clear, \ClearAny{} and \ClearPre{} of $c$-column Tetris are $\NP$-complete, already on boards with no full row and no empty row.
\end{theorem}

Theorems~\ref{thm:six} and~\ref{thm:sixclear} use different boards. On the boards of Theorem~\ref{thm:six} no row can ever clear, so they say nothing about clearing; the completeness play uses only start orientations, translations and drops and is legal under every rotation model (Proposition~\ref{prop:sixcomp}). The soundness part of Theorem~\ref{thm:sixclear} also holds under \Rd{ROT-BOX}, but its completeness play does not (Propositions~\ref{prop:sclcomp} and~\ref{prop:sclsound}). The proofs of Theorems~\ref{thm:six} and~\ref{thm:sixclear} are written out by hand; exhaustive enumerations confirm their local steps and their completeness plays (Appendix~\ref{app:checks}).

There is one threshold per problem and rotation model: $\rS$ ($\rC$) is the least $r$ for which $r$-row \Surv{} (\Clear) is $\NP$-complete, and $\cS$, $\cC$ are defined alike for columns. Lower bounds assume $\PP\ne\NP$.

\begin{corollary}\label{cor:thresholds}
$\rS,\rC\in\{2,3\}$ for every member of \Rd{ROT-REAS} and for each of \Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS}. $\cS,\cC\in\{3,4,5,6\}$ for \Rd{ROT-INST}; $\cS\in\{3,4,5,6\}$ and $\cC\in\{3,4,5,6,7\}$ for \Rd{ROT-BOX}.
\end{corollary}

\begin{table}[t]
\centering\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & \multicolumn{3}{c}{rows} & \multicolumn{3}{c}{columns}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
rotation model & $r^*$, ACD & $r^*$, Thm.~\ref{thm:rows} & $r^*$, \cite{pei26b} & $c^*$, ACD & $\cS$, Thms.~\ref{thm:cols}--\ref{thm:sixclear} & $\cC$, Thms.~\ref{thm:cols}--\ref{thm:sixclear}\\
\midrule
every member of \Rd{ROT-REAS} & $[2,4]$ & $[2,3]$ & $[2,3]$ & $[3,8]$ & $[3,8]$ & $[3,8]$\\
\Rd{ROT-INST} (a member) & $[2,4]$ & $[2,3]$ & $2$ & $[3,8]$ & $[3,6]$ & $[3,6]$\\
\Rd{ROT-BOX} & $\ge2$ & $[2,3]$ & $2$ & $\ge3$ & $[3,6]$ & $[3,7]$\\
\Rd{ROT-SRS} & $\ge2$ & $[2,3]$ & $2$ & $\ge3$ & $\ge3$ & $\ge3$\\
\bottomrule
\end{tabular}
\caption{Bounds on the thresholds, assuming $\PP\ne\NP$. The bounds on $r^*$ and ACD's bounds on $c^*$ hold for survival and for clearing alike. ACD's upper bounds are stated for the class \Rd{ROT-REAS}; for the two non-members only their lower bounds apply as stated (Section~\ref{sec:problems}). The column \cite{pei26b} is the companion paper on two rows; its first row holds for each member separately, and whether $r^*=2$ for every member is open there.}\label{tab:bounds}
\end{table}

For Theorems~\ref{thm:rows} and~\ref{thm:cols} both thresholds move, for survival and for clearing: yes-instances of 3-Partition map to instances on which some play clears the board with the last piece, and no-instances to instances on which no play survives. For the members of \Rd{ROT-REAS}, Theorem~\ref{thm:rows} improves ACD's $r^*\le4$ to $r^*\le3$, so for rows only ACD's conjecture $r^*=2$ remains. For \Rd{ROT-BOX} and \Rd{ROT-SRS}, ACD's theorems do not apply by their statement, and Theorem~\ref{thm:rows} gives $r^*\le3$ directly (Table~\ref{tab:bounds}). A companion paper proves ACD's conjecture under \Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS}, and under one further member of \Rd{ROT-REAS}: $\rS=\rC=2$ for these models \cite[Cor.~E]{pei26b}. Whether $r^*=2$ for every member of \Rd{ROT-REAS} remains open \cite{pei26b}.

Theorem~\ref{thm:cols} improves $c^*\le8$ to $c^*\le7$ for \Rd{ROT-INST} and gives $c^*\le7$ for \Rd{ROT-BOX}. It does not settle $c^*$ for the class: its soundness holds for every member (Proposition~\ref{prop:colsound}), but its completeness turns pieces next to walls, which a member may refuse. Its completeness also holds under \Rd{ROT-SRS}, where soundness is open. Theorem~\ref{thm:six} lowers the survival bound to $\cS\le6$ under \Rd{ROT-INST} and \Rd{ROT-BOX}, and Theorem~\ref{thm:sixclear} lowers the clearing bound to $\cC\le6$ under \Rd{ROT-INST}. Their scope is the reverse of that of Theorem~\ref{thm:cols}: the completeness play of Theorem~\ref{thm:six} uses only start orientations, translations and drops, so it is legal under every rotation model, while both soundness proofs use the turns of \Rd{ROT-INST} and \Rd{ROT-BOX}. The completeness play of Theorem~\ref{thm:sixclear} turns one piece, and under \Rd{ROT-BOX} that piece cannot reach its target, so for clearing under \Rd{ROT-BOX} the bound stays at seven (Theorem~\ref{thm:cols}).
To our knowledge, version~1 of this paper gave the first $\NP$-hardness results for Tetris with tetrominoes on fewer than four rows or fewer than eight columns.

\paragraph{The idea.} Breukelaar et al.\ and ACD turn each bin of a 3-Partition instance into a bucket and each number into a group of pieces \cite{bdh04}, \cite[\S4]{acd20}. We exchange the roles: each number $a$ becomes a bucket of cross-section two without notches, whose only fill uses the word $\pJ\,\pO^a\,\pL$ (an opener forced at the far end, $a$ fillers, a closer), and each bin becomes a \emph{window} $\pJ^3\pO^T\pL^3$ of the sequence. There are as many $\pJ$'s and $\pL$'s as buckets, and the $\pO$'s of a window can only go to the three buckets that its $\pJ$'s opened and its $\pL$'s must close full.

The seven-column board keeps this scheme with buckets two cells wide, between a corridor and an alley. On six columns a bucket is a shaft one cell wide, and its fillers are vertical $\pI$'s; a window is $\pO^3\pI^T\pJ^6$. A shaft one cell wide cannot take an opener other than an $\pI$ from above, so the opener $\pO$ enters from the corridor through a gap two rows high at the bottom of the shaft, and the $\pI$'s enter through a gap four rows high at the top, which then holds the two closers $\pJ$. Only a vertical $\pI$ can cover the inner cells of a shaft, and the windows contain exactly as many $\pI$'s as these cells need in total, so every $\pI$ of a window is a filler. Rows are kept from clearing in two ways. For survival, every row below the top has a sealed hole, and the lid over the holes is held in place by a cell of the top row that partial lock out makes uncoverable, so no row ever clears. For clearing, the holes become an alley under a lock in the two top rows, enclosed by filled cells, which only the one $\pL$ of the sequence fits.

\paragraph{Credits.} The offline model, the rotation conditions (1)--(5), and the reduction from 3-Partition with buckets are due to Breukelaar et al.\ \cite{bdh04}. The board families, the class of reasonable rotation models, partial lock out, and the devices we reuse are ACD's \cite{acd20}: the two sealed holes of our lock are their right filler \cite[\S5, p.~15, Fig.~18]{acd20}, and the corridor, the alley and the padding to more columns come from their $8$-column board \cite[\S4]{acd20}; on six columns, the alley that a lock keeps closed until one key piece opens it follows their alley and $\pT$-lock \cite[\S4.1.2]{acd20}. 3-Partition is strongly $\NP$-complete by Garey and Johnson \cite[SP15]{gj79}, as stated in \cite[Thm.~1]{bdh04}; we use the form of \cite[Def.~4.2]{acd20} without its bounds on the numbers. New here are the exchange of numbers and bins, the notch-free buckets with fill word $\pJ\,\pO^a\,\pL$, the windows $\pJ^3\pO^T\pL^3$, the counting arguments, and the open $\pI$-slot of the lock; for seven columns, the frame, the corridor lemma and the $\pZ$-choke condition; for six columns, the shafts with an opener entering from the side, the count of $\pI$'s, the top-row pit, the corridor lemma for several pinched cells, and the enclosed lock.

\paragraph{Related and concurrent work.} ACD proved hardness on narrow boards for pieces of unbounded size: $3$-column and $2$-row Tetris with $O(n)$-cell pieces on an empty board are $\NP$-complete \cite[Thms.~6.2, 6.3]{acd20}. Our results are the first at these sizes for tetrominoes, not for falling-block games in general. Later complexity results consider unbounded boards, with few piece types \cite{mdh24} or a single piece type \cite{bdh26}, and restate $8$ columns and $4$ rows as the known thresholds. In concurrent work, Ishibashi, Yoshinaka and Shinohara prove that Tetris survival is $\NP$-complete with only $\pO$ pieces \cite{iys26}; their board is unbounded, and their vertical shafts two cells wide are filled by $\pO$ pieces only.

\paragraph{Organization.} Section~\ref{sec:model} gives the model. Sections~\ref{sec:rowcons}--\ref{sec:rowproof} prove Theorem~\ref{thm:rows}, Section~\ref{sec:cols} proves Theorem~\ref{thm:cols}, and Sections~\ref{sec:six} and~\ref{sec:sixclear} prove Theorems~\ref{thm:six} and~\ref{thm:sixclear}; Corollary~\ref{cor:thresholds} is proved in Sections~\ref{sec:rowproof} (rows) and~\ref{sec:sixclear} (columns). Section~\ref{sec:discussion} discusses the constructions, Section~\ref{sec:open} lists open problems, and Appendix~\ref{app:checks} reports the computer checks.

\section{The model}\label{sec:model}

We use ACD's model \cite[\S2]{acd20}, which extends that of Breukelaar et al.\ \cite[\S2]{bdh04}, and name each modelling choice.

\subsection{Board, pieces and moves}\label{sec:board}

\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Board} (\Rd{TB($c$,$r$)}). Columns $1,\dots,c$ from left to right, rows $1,\dots,r$ from bottom to top; each cell is \emph{filled} or \emph{unfilled}, and $B$ is the set of filled cells. Cells are written $(x,y)$ with $x$ the column. Columns $0$ and $c+1$ and row $0$ are walls and count as filled. Above row $r$ the columns $1,\dots,c$ are open without bound (\Rd{ABOVE-$\infty$}).
\item \emph{Pieces and sequence} (\Rd{PIECES-7}, \Rd{SEQ-FREE}). The seven tetrominoes $\pI,\pO,\pT,\pS,\pZ,\pJ,\pL$ of Figure~\ref{fig:rows}; the sequence $p_1,\dots,p_n$ is an arbitrary list given in advance. A \emph{state} of a piece is its orientation and position, as the rotation model records them, and determines its four cells.
\item \emph{Entry} (\Rd{ENTRY-ABOVE}). Each piece starts in a state of the player's choice, orientation included, with its cells in columns $1,\dots,c$ and wholly above row $r$.
\item \emph{Moves} (\Rd{AG-$\infty$}, \Rd{LOCK-DROP}). $\mathsf L$, $\mathsf R$ (one column), $\mathsf D$ (one row down), and turns $\mathsf{CW}$, $\mathsf{CCW}$ as defined by the rotation model, any number between two $\mathsf D$'s. A translation is legal if every new cell is in columns $1,\dots,c$, in a row $\ge1$, and unfilled. When $\mathsf D$ is not legal the piece \emph{locks}. The \emph{lock placements} of a piece are the cell sets of the states reachable from the entry in which $\mathsf D$ is not legal. There is no hard drop and no hold.
\item \emph{Loss} (\Rd{LOSS-PLO}, partial lock out). If a locked piece has a cell above row $r$, the player loses at once, before any row clears \cite[\S2]{acd20}.
\item \emph{Row clears} (\Rd{CLEAR-NAIVE}). After a lock without loss, every full row is removed and every remaining filled cell moves down by the number of removed rows below it.
\end{itemize}
A \emph{play of pieces $1,\dots,t$} places each of them at one of its lock placements on the board left by the previous one, without loss.

\subsection{Rotation models}\label{sec:rot}

A rotation model decides, for every board, state and direction, whether a turn is legal and which state it produces. Breukelaar et al.\ require \cite[\S2, p.~6]{bdh04}: (1) a legal turn changes the orientation by a quarter turn in the given direction and may change the position, and an illegal turn changes nothing; (2) legality depends only on a neighbourhood of the piece of bounded size; (3) if that neighbourhood is unfilled, the turn is legal; (4) a legal turn never puts the piece on a filled cell; and (5) the model is reasonable: (5a) no jump and (5b) no squeeze. ACD restate the two restrictions and add horizontal passage \cite[\S2, p.~3]{acd20}. We formalize them as follows.

Let $U(B)$ be the \emph{unfilled space}: the cells of columns $1,\dots,c$ in rows $\ge1$ that are not in $B$, the cells above row $r$ included. A cell $q\in U(B)$ is a \emph{choke} if its two horizontal neighbours, or its two vertical neighbours, are filled (walls included), and $q$ is a cut cell of its $4$-connected component of $U(B)$. A \emph{sealed side} of $q$ is a component of $U(B)\setminus\{q\}$ that contains no cell above row $r$.

\begin{definition}[the class \Rd{ROT-REAS}]\label{def:reas}
A rotation model is a member of \Rd{ROT-REAS} if:
\begin{enumerate}[label=(\arabic*),nosep]
\item it satisfies conditions (1)--(4) of Breukelaar et al., its turns are computable in polynomial time, and it has \emph{bounded displacement}: a legal turn moves the position of the piece by at most a constant number of cells;
\item (\emph{no jump}) for every legal turn $P\to P'$, the states $P$ and $P'$ lie in one component of $U(B)$;
\item (\emph{no squeeze}, \Rd{SQ-REACH}) for every board $B$, choke $q$ and sealed side $S$ of $q$, no state of a piece other than $\pI$ that is reachable from the entry has a cell in $S$ outside the column of $q$ (if the horizontal neighbours of $q$ are filled) or outside the row of $q$ (if its vertical neighbours are filled).
\end{enumerate}
The alternative reading \Rd{SQ-STEP} of item~(3) forbids only a turn that takes a piece other than $\pI$ from a state with no cell in $S$ to a state with a cell in $S$ outside the column (row) of $q$.
\end{definition}

Item~(2) is condition (5a) of Breukelaar et al.\ and ACD's first restriction; their (5a) asks for a path of unfilled cells \emph{of the board}, a stricter reading that only forbids more turns, so our arguments hold under both. In item~(3), walls count as filled, as in the sentinels of Breukelaar et al.~\cite[\S2, p.~5]{bdh04}, and ACD's ``partition the unfilled space into two connected components'' is read for the component of $q$. \Rd{SQ-REACH} is the form ACD's proofs use (a choke ``through which no pieces but'' the $\pI$ can pass \cite[p.~9]{acd20}); condition (5b), about rotating into the region, read per turn has the form of \Rd{SQ-STEP}. On reachable states \Rd{SQ-REACH} implies \Rd{SQ-STEP}. The allowance on the line of $q$ is what translations achieve: in every model a $\pJ$ or $\pL$ can push one cell past a one-cell choke, on its line. Item~(1) adds conditions (1)--(4), which ACD do not restate, and bounded displacement: condition (2) limits only whether a turn is legal, not where the piece lands, and with unbounded room above the board a model without it could move a piece from any height straight into the board. A member may refuse every turn near a filled cell or a wall, so a completeness argument for the whole class may use only the entry orientation, translations and drops, and a soundness argument only (2) and (3).

\paragraph{Concrete models.} \Rd{ROT-INST} is the \emph{instantaneous} rotation model of Breukelaar et al.\ \cite[\S2, p.~6, Figs.~1--2]{bdh04}: a turn rotates the piece by a quarter turn about its centre, a cell of the piece (for $\pJ$ and $\pL$ the middle of the long side; for $\pT$ the middle of the bar; for $\pS$ and $\pZ$, in their vertical base orientation, the cell of the right column in the middle row; for $\pI$, horizontal, the second cell from the left; the $\pO$ turns into itself), and fails if a new cell is filled or outside the board. \Rd{ROT-BOX} is the \emph{Tetris rotation model} of Breukelaar et al.\ \cite[\S6.4, Fig.~12]{bdh04}: each piece type has a $k\times k$ box ($k=2$ for $\pO$, $4$ for $\pI$, $3$ otherwise); in each orientation the piece's bounding box is centred in it, shifted left and up when the centring is not aligned with the grid; a turn keeps the box, replaces the shape by its quarter-turned version, and fails if a new cell is filled or outside. \Rd{ROT-SRS} is the Super Rotation System, with the shapes and kick tables of \cite[Tables~1--2]{bdh26}: a turn tries five translations of the rotated shape in a fixed order, each by at most two cells in each direction, and takes the first legal one ($\pO$ never moves).

\begin{lemma}\label{lem:models}
\Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS} satisfy conditions (1)--(4) of Breukelaar et al., are computable in constant time per turn, have bounded displacement ($0$ for \Rd{ROT-INST} and \Rd{ROT-BOX}, at most $2$ in each coordinate for \Rd{ROT-SRS}), and satisfy the no-jump condition. \Rd{ROT-INST} is a member of \Rd{ROT-REAS}, under \Rd{SQ-REACH} and under \Rd{SQ-STEP}.
\end{lemma}

\begin{proof}
Conditions (1)--(4), the running time and the displacement are immediate from the definitions. No jump: a turn of \Rd{ROT-INST} keeps the centre cell. For \Rd{ROT-BOX}, inspection of the seven shapes of \cite[Fig.~12]{bdh04} shows that the two states of every turn share a cell. For \Rd{ROT-SRS}, an enumeration of all $248$ triples (piece, turn, kick test) shows that the old and the new cells form one $4$-connected set (Appendix~\ref{app:checks}). In all three cases $P\cup P'$ is connected and unfilled, so $P$ and $P'$ lie in one component. That \Rd{ROT-INST} satisfies \Rd{SQ-REACH} is shown by a local enumeration over every move of every piece other than $\pI$ (Appendix~\ref{app:checks}); \Rd{SQ-STEP} follows. We use membership only to compare our bounds with ACD's.
\end{proof}

\begin{remark}[two non-members]\label{rem:nonmembers}
\Rd{ROT-BOX} and \Rd{ROT-SRS} are not members of \Rd{ROT-REAS}, under either reading of item~(3). Write boards as rows from top to bottom. On the $5\times6$ board \texttt{.....}, \texttt{.....}, \texttt{\#.\#\#.}, \texttt{\#..\#.}, \texttt{\#..\#.}, \texttt{\#..\#.}, the cell $q=(2,4)$ is a choke whose sealed side is $\{2,3\}\times\{1,2,3\}$. Under \Rd{ROT-BOX} an $\pL$ dropped onto $(2,4),(2,5),(3,5),(4,5)$, with its stem in $q$, turns counterclockwise to $(2,3),(2,4),(2,5),(3,3)$, so $(3,3)$ lies in the sealed side off the column of $q$, and then drops to $(2,1),(2,2),(2,3),(3,1)$. Breukelaar et al.\ state that their Tetris rotation model is reasonable \cite[\S6.4, p.~26]{bdh04}; under our reading of their condition (5b), this configuration does not fit that statement. On the $5\times6$ board \texttt{.....}, \texttt{.....}, \texttt{.\#...}, \texttt{\#\#\#.\#}, \texttt{\#\#..\#}, \texttt{\#\#.\#\#}, a $\pZ$ dropped onto $(2,5),(3,5),(3,4),(4,4)$ turns clockwise under \Rd{ROT-SRS}, with the fourth kick test, to $(3,1),(3,2),(4,2),(4,3)$, through the choke $(4,3)$ into its sealed side $\{(3,1),(3,2),(4,2)\}$. ACD state that their class includes SRS \cite[\S2, p.~3]{acd20}; with the formal reading above it does not, so we treat \Rd{ROT-SRS} separately.
\end{remark}

\subsection{Decision problems and thresholds}\label{sec:problems}

The input is $c$, $r$, the board ($cr$ cells) and the sequence; its size is $cr+n$. Boards have no full row (\Rd{WF-ASIF}); Breukelaar et al.\ also forbid an empty row below a filled cell \cite[\S2, p.~5]{bdh04} (\Rd{WF-BDH}), and all our instances satisfy this stronger condition.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \Surv: is there a play of all $n$ pieces?
\item \Clear: is there a play of all $n$ pieces after which the board is empty?
\item \ClearAny: is there a play of all $n$ pieces such that the board is empty after some piece $t\ge1$?
\item \ClearPre: is there $t\ge1$ and a play of pieces $1,\dots,t$ after which the board is empty?
\end{itemize}
A yes-instance of \Clear{} is a yes-instance of the other three problems. ACD's ``survive or clear the board'' \cite[Thms.~4.1, 5.1]{acd20} is \Surv{} and \Clear.

\paragraph{Families and thresholds.} In \emph{$c$-column Tetris} $c$ is fixed and $r$ and the sequence are part of the input; in \emph{$r$-row Tetris} $r$ is fixed. For a rotation model, $\cS$ ($\cC$) is the least $c$ such that $c$-column \Surv{} (\Clear) is $\NP$-complete, and $\rS$, $\rC$ are defined alike for rows. ACD prove their bounds for both problems at once. Their row lower bound holds for every rotation model, since on one row only a horizontal $\pI$ fits \cite[Prop.~3.1]{acd20}. Their $2$-column algorithm \cite[Thm.~3.2]{acd20} applies to boards without an empty row below a filled cell (its stack alphabet has no empty row, p.~4) and to \Rd{ROT-INST}, \Rd{ROT-BOX}, \Rd{ROT-SRS} and every member of \Rd{ROT-REAS}: in a strip of width two no piece other than the $\pO$ can turn, as every quarter turn of another piece needs width three, and under these models a turn of the $\pO$ does not carry it past a filled cell. Their upper bounds \cite[Thms.~4.1, 5.1]{acd20} are stated for their class.

\begin{proposition}[membership in $\NP$]\label{prop:np}
If the rotation model satisfies conditions (1)--(4) of Breukelaar et al., its turns are computable in polynomial time, and it has bounded displacement, then \Surv, \Clear, \ClearAny{} and \ClearPre{} are in $\NP$.
\end{proposition}

\begin{proof}
This is ACD's observation that the problems are in $\NP$ \cite[\S2]{acd20}, in the form of \cite[Lemma~1]{bdh04}. A certificate gives $t$ where needed and, for each piece, a start state and a sequence of moves to a state in which $\mathsf D$ is not legal. The last state of a trajectory that lies wholly above the board is itself a start state, so we may assume that every later state has a cell in rows $1,\dots,r$; there are $O(cr)$ such states, so a trajectory without repeated states has polynomial length. By bounded displacement, the start state is at most a constant number of rows above the board. The verifier replays every move with the polynomial-time turn function, applies the rules of lock, loss and row clears, and checks the objective.
\end{proof}

\section{Three rows: the construction}\label{sec:rowcons}

\paragraph{3-Partition.} Given positive integers $a_1,\dots,a_{3s}$ and $T$ with $\sum_i a_i=sT$, can $\{1,\dots,3s\}$ be partitioned into $s$ triples whose numbers each sum to $T$? This problem is $\NP$-complete in the strong sense \cite[SP15]{gj79}, \cite[Thm.~1]{bdh04}, so it stays $\NP$-hard with the numbers in unary. ACD's Definition~4.2 \cite[pp.~5--6]{acd20} also requires $T/4<a_i<T/2$, which implies $a_i\ge1$; we do not use the bounds, but we use $a_i\ge1$.

The three rows are called $\tp$ (row $3$), $\md$ and $\bt$ (row $1$). Within a gadget, columns are numbered locally from $1$.

\paragraph{Buckets.} For $a\ge1$ let $K=2a+2$. The bucket $B(a)$ occupies $K+7=2a+9$ consecutive columns, and its unfilled cells are
\[
\tp:\ K+1,\dots,K+6;\qquad \md:\ 1,\dots,K+5;\qquad \bt:\ 3,\dots,K+3.
\]
All other cells of these columns are filled; in particular columns $1,\dots,K$ of the top row form the \emph{roof}, and column $K+7$ is filled in all three rows. The bucket has $6+(K+5)+(K+1)=4(a+4)$ unfilled cells. The part under the roof is the \emph{channel}, and its left end is the \emph{far end}. The intended fill (Figure~\ref{fig:rows}) is, in this order:
\begin{itemize}[leftmargin=*,nosep]
\item $\pJ$ on $(1,\md),(2,\md),(3,\md),(3,\bt)$;
\item $\pO_k$ on columns $2k+2,2k+3$, rows $\bt$ and $\md$, for $k=1,\dots,a$ (so $\pO_a$ is on columns $K,K+1$);
\item $\pL$ on $(K+1,\tp),(K+2,\tp),(K+2,\md),(K+2,\bt)$;
\item $\pT_a$ on $(K+3,\bt),(K+3,\md),(K+3,\tp),(K+4,\md)$, and $\pT_b$ on $(K+4,\tp),(K+5,\tp),(K+6,\tp),(K+5,\md)$.
\end{itemize}
The bucket's \emph{fill word} is $\pJ\,\pO^a\,\pL\,\pT\,\pT$.

\paragraph{The lock.} Eleven columns. The top row is unfilled in columns $2$--$5$ (the \emph{top hole}), the middle row in columns $7$--$10$ (the \emph{mid hole}), the bottom row in columns $2$--$5$ (the \emph{bot hole}); every other cell is filled. The top hole lies on filled cells and is open to the region above the board; the mid and bot holes are sealed components of unfilled cells. The sealed holes are ACD's right filler, four empty cells in every row below the top four, to the right of the columns empty higher up, filled by $\pI$'s at the end \cite[\S5, p.~15, Fig.~18]{acd20}. The top hole replaces ACD's $\pT$-lock and $\pO$-lock; an $\pI$-slot open to the top works because no $\pI$ precedes the end of our sequence, whereas ACD's sequences contain $\pI$'s earlier \cite[p.~15]{acd20}.

\paragraph{The instance $G(P)$.} For $P=(a_1,\dots,a_{3s};T)$, the $3$-row board consists, from left to right, of a filled column, the buckets $B(a_1),\dots,B(a_{3s})$, each followed by a filled column, and the lock. The sequence is
\[
(\pJ^3\,\pO^T\,\pL^3)^s\ \ \pT^{6s}\ \ \pI^3 .
\]
Its first part consists of $s$ \emph{windows} $\pJ^3\pO^T\pL^3$.

\begin{lemma}\label{lem:rowinst}
The board of $G(P)$ has $2sT+30s+12$ columns and no full or empty row, the sequence has $sT+12s+3$ pieces, and $G(P)$ is computable in time polynomial in $sT$. The pieces before the first $\pI$ have total area $4(sT+12s)$, which is the number of unfilled cells of the buckets.
\end{lemma}

\begin{proof}
Width: $(3s+1)+\sum_i(2a_i+9)+11=2sT+30s+12$. Every row has an unfilled cell of the lock and a filled cell in column $1$. The area count is $\sum_i4(a_i+4)=4(sT+12s)$. With the numbers in unary, all of this is polynomial in the input size.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
\begin{scope}
\WallsBucketThree
\draw[gray!60,line width=0.15pt,step=1] (0,0) grid (13,3);
\draw[line width=0.6pt] (0,0) rectangle (13,3);
\foreach \c in {1,...,13} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[left,font=\scriptsize] at (0,2.5) {$\tp$};
\node[left,font=\scriptsize] at (0,1.5) {$\md$};
\node[left,font=\scriptsize] at (0,0.5) {$\bt$};
\node[above,font=\scriptsize] at (3,3) {roof};
\node[above,font=\scriptsize] at (9,3) {opening};
\node[font=\scriptsize] at (6.5,-1.4) {(a) $B(2)$};
\end{scope}
\begin{scope}[shift={(15,0)}]
\WallsBucketThree
\fill[cJ] (0,1) rectangle +(1,1) (1,1) rectangle +(1,1) (2,0) rectangle +(1,1) (2,1) rectangle +(1,1);
\fill[cL] (6,2) rectangle +(1,1) (7,0) rectangle +(1,1) (7,1) rectangle +(1,1) (7,2) rectangle +(1,1);
\fill[cO] (3,0) rectangle +(1,1) (3,1) rectangle +(1,1) (4,0) rectangle +(1,1) (4,1) rectangle +(1,1) (5,0) rectangle
+(1,1) (5,1) rectangle +(1,1) (6,0) rectangle +(1,1) (6,1) rectangle +(1,1);
\fill[cT] (8,0) rectangle +(1,1) (8,1) rectangle +(1,1) (8,2) rectangle +(1,1) (9,1) rectangle +(1,1) (9,2) rectangle
+(1,1) (10,1) rectangle +(1,1) (10,2) rectangle +(1,1) (11,2) rectangle +(1,1);
\draw[gray!60,line width=0.15pt,step=1] (0,0) grid (13,3);
\draw[line width=0.7pt] (0,1)--(0,2) (0,1)--(1,1) (0,2)--(1,2) (1,1)--(2,1) (1,2)--(2,2) (2,0)--(2,1) (2,0)--(3,0)
(2,2)--(3,2) (3,0)--(3,1) (3,0)--(4,0) (3,1)--(3,2) (3,2)--(4,2) (4,0)--(5,0) (4,2)--(5,2) (5,0)--(5,1) (5,0)--(6,0)
(5,1)--(5,2) (5,2)--(6,2) (6,0)--(7,0) (6,2)--(6,3) (6,2)--(7,2) (6,3)--(7,3) (7,0)--(7,1) (7,0)--(8,0) (7,1)--(7,2)
(7,3)--(8,3) (8,0)--(8,1) (8,0)--(9,0) (8,1)--(8,2) (8,2)--(8,3) (8,3)--(9,3) (9,0)--(9,1) (9,1)--(10,1) (9,2)--(9,3)
(9,2)--(10,2) (9,3)--(10,3) (10,1)--(10,2) (10,1)--(11,1) (10,3)--(11,3) (11,1)--(11,2) (11,2)--(12,2) (11,3)--(12,3)
(12,2)--(12,3);
\path[font=\scriptsize\sffamily] (0.5,1.5) node {J} (1.5,1.5) node {J} (2.5,0.5) node {J} (2.5,1.5) node {J} (3.5,0.5)
node {O} (3.5,1.5) node {O} (4.5,0.5) node {O} (4.5,1.5) node {O} (5.5,0.5) node {O} (5.5,1.5) node {O} (6.5,0.5) node
{O} (6.5,1.5) node {O} (6.5,2.5) node {L} (7.5,0.5) node {L} (7.5,1.5) node {L} (7.5,2.5) node {L} (8.5,0.5) node {T}
(8.5,1.5) node {T} (8.5,2.5) node {T} (9.5,1.5) node {T} (9.5,2.5) node {T} (10.5,1.5) node {T} (10.5,2.5) node {T}
(11.5,2.5) node {T};
\draw[line width=0.6pt] (0,0) rectangle (13,3);
\foreach \c in {1,...,13} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (6.5,-1.4) {(b) its intended fill $\pJ\,\pO\,\pO\,\pL\,\pT_a\,\pT_b$};
\end{scope}
\begin{scope}[shift={(0,-5.2)}]
\fill[fillc] (0,0) rectangle +(1,3) (1,1) rectangle +(4,1) (5,0) rectangle +(1,3) (6,0) rectangle +(4,1) (6,2)
rectangle +(4,1) (10,0) rectangle +(1,3);
\draw[gray!60,line width=0.15pt,step=1] (0,0) grid (11,3);
\draw[line width=0.6pt] (0,0) rectangle (11,3);
\foreach \c in {1,...,11} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize,fill=white,inner sep=0.5pt] at (3,2.5) {top hole};
\node[font=\scriptsize,fill=white,inner sep=0.5pt] at (8,1.5) {mid hole};
\node[font=\scriptsize,fill=white,inner sep=0.5pt] at (3,0.5) {bot hole};
\node[font=\scriptsize] at (5.5,-1.4) {(c) the lock};
\end{scope}
\begin{scope}[shift={(15,-5.2)},x=0.27cm,y=0.27cm]
\foreach \x/\y in {0/1,1/1,2/1,3/1} \filldraw[fill=cI,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\y in {5/1,6/1,5/2,6/2} \filldraw[fill=cO,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\y in {8/1,9/1,10/1,9/2} \filldraw[fill=cT,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\y in {12/1,13/1,13/2,14/2} \filldraw[fill=cS,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\y in {16/2,17/2,17/1,18/1} \filldraw[fill=cZ,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\y in {20/2,20/1,21/1,22/1} \filldraw[fill=cJ,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\y in {24/1,25/1,26/1,26/2} \filldraw[fill=cL,line width=0.4pt] (\x,\y) rectangle +(1,1);
\foreach \x/\l in {2/I,6/O,9.5/T,13.5/S,17.5/Z,21.5/J,25.5/L} \node[font=\small\sffamily] at (\x,-0.4) {\l};
\node[font=\scriptsize] at (13.5,-2.6) {(d) the seven pieces};
\end{scope}
\end{tikzpicture}
\caption{The $3$-row gadgets. (a) The bucket $B(2)$ ($K=6$, local columns $1$--$13$); filled cells are grey. (b) Its intended fill, with $\pO_1,\pO_2$ in the channel and $\pT_a$, $\pT_b$ at the opening. (c) The lock; the mid and bot holes are sealed, and the top hole admits only an $\pI$. (d) The letters used for the pieces.}\label{fig:rows}
\end{figure}

\section{Three rows: completeness}\label{sec:rowcomp}

\begin{lemma}\label{lem:rowcomp}
If $P$ is a yes-instance of 3-Partition, then under every rotation model some play of $G(P)$ places all pieces and leaves the board empty after the last piece. The play uses only start orientations and the moves $\mathsf L$, $\mathsf R$ and $\mathsf D$.
\end{lemma}

\begin{proof}
Let $S_1,\dots,S_s$ be triples with sum $T$. In window $j$ the three $\pJ$'s go to the far ends of the buckets of $S_j$, the $T$ pieces $\pO$ fill their channels ($a_i$ of them to $B(a_i)$, from left to right), and the three $\pL$'s go to the same buckets. Then come $\pT_a$ in every bucket, $\pT_b$ in every bucket, and the three $\pI$'s. Each piece starts above the opening of its bucket (or above the lock) in its final orientation and moves by $\mathsf L$, $\mathsf R$, $\mathsf D$ only (local columns):
\begin{itemize}[leftmargin=*,nosep]
\item $\pJ$ (three in a row, the fourth below the right end) is lowered through columns $K+1,\dots,K+3$ until its lower cell is in row $\bt$, then moved left onto $(1,\md),(2,\md),(3,\md),(3,\bt)$; the cells it sweeps are unfilled. Under the roof it moves left while $\mathsf D$ is blocked, up to $K$ times in a row (\Rd{AG-$\infty$}).
\item $\pO_k$ is lowered through the opening into the two lower rows and moved left until it touches the previous piece.
\item $\pL$ (two cells in the top row, the right one continuing down) is lowered at columns $K+1,K+2$; $\pT_a$ (a column of three, the middle cell extended right) at columns $K+3,K+4$; $\pT_b$ (three in a row, the middle extended down) at columns $K+4,\dots,K+6$.
\item Now every bucket is full and the top row is full except the top hole. The first $\pI$ fills it and the top row clears; the mid hole is then under an empty top row, and the second $\pI$ fills it and clears its row; the third fills the bot hole, and the board is empty.
\end{itemize}
No piece locks with a cell above row $3$. Translations and drops are legal whenever their target cells are unfilled, in every rotation model.
\end{proof}

\section{Three rows: soundness}\label{sec:rowsound}

Throughout this section the rotation model satisfies the no-jump condition, and we fix a play of $G(P)$ that places every piece before the first $\pI$ without loss.

\begin{definition}
A placement (four cells forming a piece) is \emph{admissible} on a board if (a) its cells are unfilled cells of the board, (b) they lie in the component of $U(B)$ that contains the region above the board, and (c) the piece cannot move down by one row.
\end{definition}

\begin{lemma}\label{lem:admissible}
On every board, under every rotation model with the no-jump condition, every lock placement that does not lose is admissible.
\end{lemma}

\begin{proof}
A piece starts wholly above the board, in the component of $U(B)$ that contains that region. A translation by one cell keeps the old and the new cells joined within their union, and a turn keeps them in one component by the no-jump condition. So every state the piece reaches lies in that component. A lock that does not lose lies inside the board (\Rd{LOSS-PLO}), which gives (a) and (b), and (c) is \Rd{LOCK-DROP}.
\end{proof}

\begin{lemma}[exact fill]\label{lem:exactfill}
Before the first $\pI$ locks no row clears, and the pieces placed so far tile the union of the buckets exactly: every such piece lies inside one bucket, and every unfilled cell of every bucket is covered.
\end{lemma}

\begin{proof}
Until an $\pI$ is placed, no piece has a cell in the lock. The mid and bot holes touch no other unfilled cell, so by Lemma~\ref{lem:admissible} no piece enters them. A piece with a cell in the top hole lies inside the board and is connected, and the only unfilled board cells adjacent to the top hole are its own cells, so the piece would be the horizontal $\pI$ on the top hole. Hence every row keeps an unfilled cell of the lock, and no row clears. The other unfilled cells are the buckets'. Two buckets, and a bucket and the lock, are separated by columns filled in all three rows, so a piece lies in one bucket. The pieces before the first $\pI$ are pairwise disjoint and have the total area of the buckets (Lemma~\ref{lem:rowinst}), so they cover the buckets.
\end{proof}

From now on, ``piece'' means a piece placed before the first $\pI$; its letter is $\pJ$, $\pO$, $\pL$ or $\pT$. Fix a bucket $B(a)$, $K=2a+2$, with local columns. In the arguments below, each orientation of a piece that is not mentioned would need a roof cell, a cell left of a covered column, or a cell below the floor.

\begin{lemma}[far end]\label{lem:farend}
The cell $(1,\md)$ is covered by a $\pJ$ on $(1,\md),(2,\md),(3,\md),(3,\bt)$. Hence every bucket contains exactly one $\pJ$, this one.
\end{lemma}

\begin{proof}
The cell $(1,\md)$ has the single unfilled neighbour $(2,\md)$, which has the single further unfilled neighbour $(3,\md)$ (below it is filled, above it is roof). So the piece contains these three cells, and its fourth cell is $(4,\md)$ (an $\pI$) or $(3,\bt)$ (the $\pJ$), as $(3,\tp)$ is roof. There are $3s$ buckets and $3s$ pieces $\pJ$.
\end{proof}

Call $f$ a \emph{flat frontier} of the play in the bucket if the cells of rows $\md$ and $\bt$ in columns $<f$ are exactly the cells covered by the pieces that lie in columns $<f$. By Lemma~\ref{lem:farend}, $f=4$ is a flat frontier.

\begin{lemma}[roof step]\label{lem:roofstep}
Let $f$ be a flat frontier with $f+2\le K$, and let $P$ be the piece covering $(f,\bt)$. Then $P$ is the $\pO$ on columns $f,f+1$, or $P$ is the $\pL$ on $(f,\md),(f+1,\md),(f+2,\md),(f,\bt)$ and the bucket contains a second $\pL$, on $(f+1,\bt),(f+2,\bt),(f+3,\bt),(f+3,\md)$.
\end{lemma}

\begin{proof}
The cells left of column $f$ are covered, and the top cells of columns $f,f+1,f+2$ are roof. \emph{Case A}: $P$ does not contain $(f,\md)$. Then $P$ contains $(f+1,\bt)$, and the piece $Q$ covering $(f,\md)$ contains $(f+1,\md)$, its only free neighbour, and then $(f+2,\md)$, since below $(f+1,\md)$ is $P$ and above it is roof. The fourth cell of $Q$ is adjacent to $(f+2,\md)$: $(f+3,\md)$ makes $Q$ an $\pI$, $(f+2,\bt)$ makes it a $\pJ$, and $(f+2,\tp)$ is roof. Neither an $\pI$ nor a second $\pJ$ exists. \emph{Case B}: $P$ contains $(f,\bt)$ and $(f,\md)$. Column $f$ is the leftmost column of $P$, and $P$ has no cell in the top row of columns $f,f+1$, so its two other cells lie in rows $\md$ and $\bt$ of columns $f+1,f+2$; the orientations of $\pS$, $\pZ$ and $\pT$ with two or three cells in their leftmost column have height three and do not fit. The possibilities are the $\pO$, the $\pL$ on $(f,\md),(f+1,\md),(f+2,\md),(f,\bt)$, and a $\pJ$ on $(f,\bt),(f+1,\bt),(f+2,\bt),(f,\md)$, which would be a second $\pJ$. If $P$ is that $\pL$, the cell $(f+1,\bt)$ has the single free neighbour $(f+2,\bt)$, which has the single further free neighbour $(f+3,\bt)$; the piece covering them is completed by $(f+4,\bt)$, an $\pI$, or by $(f+3,\md)$, an $\pL$.
\end{proof}

\begin{lemma}[end region]\label{lem:endregion}
Let $R$ be the part of the bucket in columns $\ge K$: the cells $\md$ $K,\dots,K+5$, $\bt$ $K,\dots,K+3$ and $\tp$ $K+1,\dots,K+6$ ($16$ cells). Suppose that $f=K$ is a flat frontier.
\begin{enumerate}[label=(\roman*),nosep]
\item $R$ cannot be covered by pieces $\pO$ and $\pT$ alone.
\item If $R$ is covered by pieces from $\{\pO,\pL,\pT\}$ with at most one $\pL$, in an order in which every placement is admissible and no $\pT$ comes before the $\pL$, then the pieces are, in this order: the $\pO$ on columns $K,K+1$; the $\pL$ of the intended fill; then $\pT_a$ and $\pT_b$ of the intended fill, in either order.
\end{enumerate}
\end{lemma}

\begin{proof}
Write columns relative to $K$, so that $K$ becomes column $0$. The cell $(0,\bt)$ has roof above it, so the piece covering it contains $(0,\md)$ or $(1,\bt)$. The $\pT$ on $\bt$ $0$--$2$ with fourth cell $(1,\md)$ isolates $(0,\md)$. The $\pL$ on $\bt$ $0$--$2$ with fourth cell $(2,\md)$ leaves $(0,\md)$ to a piece that must contain $(0,\md),(1,\md),(1,\tp)$ and then $(2,\tp)$, an $\pS$. The $\pL$ on $\md$ $0$--$2$ and $(0,\bt)$ leaves $(1,\bt),(2,\bt)$ to a piece that must continue to $(3,\bt)$ and then to $(3,\md)$, a second $\pL$, since $(4,\bt)$ is filled. So $(0,\bt)$ is covered by the $\pO$ on columns $0,1$. Now $(1,\tp)$ lies above that $\pO$ and has the single free neighbour $(2,\tp)$; the piece covering it contains $(1,\tp),(2,\tp)$ and then $(3,\tp)$ or $(2,\md)$. With the letters $\pO,\pL,\pT$, the possibilities are the intended $\pL$, on $(1,\tp),(2,\tp),(2,\md),(2,\bt)$, and the $\pT$ on $\tp$ $1$--$3$ and $(2,\md)$; the latter leaves $(2,\bt),(3,\bt)$, whose piece must contain $(3,\md)$ and then $(4,\md)$, an $\pS$. So it is the intended $\pL$, and this proves~(i). The cell $(3,\bt)$ now has the single free neighbour $(3,\md)$, and the piece covering it is $\pT_a$ (column $3$ and $(4,\md)$), because the alternatives are a $\pJ$, a second $\pL$ or a $\pZ$. The four remaining cells form $\pT_b$.

Order: once the $\pL$ is placed, the cells of the $\pO$ are no longer joined to the region above the board (they are enclosed by roof, the covered columns to the left, the floor and the $\pL$), so the $\pO$ comes before the $\pL$; the $\pT$'s come after the $\pL$ by hypothesis. Their mutual order is not fixed ($\pT_b$ can rest on $(5,\bt)$ and $(6,\md)$), and nothing below uses it.
\end{proof}

\begin{lemma}[bucket word]\label{lem:bucketword}
Every bucket $B(a_i)$ receives, in this order, exactly: the $\pJ$ of Lemma~\ref{lem:farend}, the $a_i$ pieces $\pO$ of the intended fill from left to right, the $\pL$ of the intended fill, and two $\pT$'s.
\end{lemma}

\begin{proof}
\emph{Every bucket contains exactly one $\pL$.} If a bucket had no $\pL$, Lemma~\ref{lem:roofstep} would apply at $f=4,6,\dots,K-2$, each time with $P$ the $\pO$, so that $f+2$ is again a flat frontier; then $f=K$ is a flat frontier and Lemma~\ref{lem:endregion}(i) is contradicted. There are $3s$ pieces $\pL$ for $3s$ buckets.

\emph{The channel.} With one $\pJ$ and one $\pL$, Lemma~\ref{lem:roofstep} gives the $\pO$'s on columns $(4,5),(6,7),\dots,(K-2,K-1)$, and $f=K$ is a flat frontier. In the play, all $\pJ$'s, $\pO$'s and $\pL$'s precede all $\pT$'s, and every placement is admissible (Lemma~\ref{lem:admissible}). The placements of the pieces of $R$ are also admissible on the board in which the channel left of column $K$ is filled: a path from a cell of $R$ to the region above the board that enters the channel left of column $K$ must leave it again through the two cells of column $K$, which are adjacent, so it can be shortened. So Lemma~\ref{lem:endregion}(ii) applies, and $R$ receives $\pO_a$, $\pL$, $\pT_a$, $\pT_b$ with the $\pO$ first and the $\pL$ before the $\pT$'s.

\emph{Order in the channel.} Each $\pO_k$ covers both channel rows of two roofed columns, so once it is placed, the channel cells to its left are no longer joined to the region above the board. Hence the $\pJ$ and $\pO_1,\dots,\pO_{k-1}$ are placed before $\pO_k$.
\end{proof}

\begin{lemma}[windows]\label{lem:windows}
For $j=1,\dots,s$, the three buckets that receive their $\pJ$ in window $j$ have numbers summing to $T$. Hence these triples form a solution of $P$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:bucketword}, the pieces of a bucket arrive in the order $\pJ$, $\pO^{a_i}$, $\pL$, $\pT$, $\pT$. Call a bucket \emph{open} from its $\pJ$ to its $\pL$. We show by induction on $j$ that no bucket is open at the start of window $j$. The three $\pJ$'s of the window are the first pieces of three distinct buckets $x,y,z$. A piece $\pO$ can only go to an open bucket, so the $T$ pieces $\pO$ of the window go to $x,y,z$, and bucket $i$ takes at most $a_i$ of them. A piece $\pL$ can only go to an open bucket that already holds all its $\pO$'s, and each bucket takes one $\pL$; the only open buckets are $x,y,z$, so the three $\pL$'s close them, and each holds all its $\pO$'s at that time, all taken from this window. Hence $a_x+a_y+a_z=T$, and no bucket is open after the window. Every bucket receives its $\pJ$ in some window, so the triples partition the indices.
\end{proof}

\section{Proof of Theorem~\ref{thm:rows}}\label{sec:rowproof}

\begin{proof}[Proof of Theorem~\ref{thm:rows}]
The map $P\mapsto G(P)$ is computable in polynomial time for $P$ in unary (Lemma~\ref{lem:rowinst}), and its boards have no full row and no empty row. If $P$ is a yes-instance, Lemma~\ref{lem:rowcomp} gives a play that ends with an empty board under every rotation model, so $G(P)$ is a yes-instance of all four problems. Conversely, let the rotation model satisfy the no-jump condition and let $G(P)$ be a yes-instance of one of the four problems. For \Surv, \Clear{} and \ClearAny{} the witnessing play places all pieces. For \ClearPre, the initial board has filled cells, which disappear only through row clears, and while no $\pI$ has locked every row keeps an unfilled cell of the lock (proof of Lemma~\ref{lem:exactfill}); so the witnessing play places every piece before the first $\pI$. In all cases Section~\ref{sec:rowsound} applies, and Lemma~\ref{lem:windows} shows that $P$ is a yes-instance. As 3-Partition is $\NP$-hard in the strong sense, this proves~(a). Under the hypotheses of~(b), membership in $\NP$ is Proposition~\ref{prop:np}, and Lemma~\ref{lem:models} and Definition~\ref{def:reas} show that the named models and every member of \Rd{ROT-REAS} satisfy them.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:thresholds}, rows]
Theorem~\ref{thm:rows} gives $\rS,\rC\le3$, and $1$-row Tetris is solvable in linear time for every board and rotation model \cite[Prop.~3.1]{acd20}.
\end{proof}

\section{Seven columns}\label{sec:cols}

This section proves Theorem~\ref{thm:cols}. Unlike the $3$-row play, the $7$-column play must turn some pieces next to walls, so its completeness depends on the rotation model; its soundness needs only the no-jump condition and the following condition.

\begin{definition}[$\pZ$-choke condition]\label{def:zchoke}
Let $z$ be an unfilled cell of the board whose two horizontal neighbours are filled (walls count as filled), and let $R$ be a set of unfilled cells of the board, with $z\notin R$, such that every unfilled neighbour of a cell of $R$ lies in $R\cup\{z\}$; the region above the board counts as unfilled. A rotation model satisfies the \emph{$\pZ$-choke condition} if for all such $B$, $z$ and $R$, no state of a $\pZ$ that is reachable from the entry has a cell in $R$.
\end{definition}

\begin{proposition}[soundness]\label{prop:colsound}
Let the rotation model satisfy the no-jump condition and the $\pZ$-choke condition. If the instance $G_7(P)$ of Section~\ref{sec:colcons} is a yes-instance of \Surv, \Clear, \ClearAny{} or \ClearPre, then $P$ is a yes-instance of 3-Partition.
\end{proposition}

\begin{proposition}[completeness]\label{prop:colcomp}
If $P$ is a yes-instance of 3-Partition, then under \Rd{ROT-INST} and under \Rd{ROT-BOX} some play of $G_7(P)$ places all pieces and leaves the board empty after the last piece.
\end{proposition}

\subsection{The \texorpdfstring{$\pZ$}{Z}-choke condition}\label{sec:zchoke}

\begin{lemma}\label{lem:zchoke}
Let $B$, $z$ and $R$ be as in Definition~\ref{def:zchoke}.
\begin{enumerate}[label=(\roman*),nosep]
\item In every rotation model, no move $\mathsf L$, $\mathsf R$ or $\mathsf D$ takes a $\pZ$ from a state with no cell in $R$ to a state with a cell in $R$.
\item Under \Rd{ROT-INST} and under \Rd{ROT-BOX}, no turn does either. Hence these two models satisfy the $\pZ$-choke condition.
\item Every member of \Rd{ROT-REAS}, under \Rd{SQ-REACH} or under \Rd{SQ-STEP}, satisfies the $\pZ$-choke condition.
\end{enumerate}
\end{lemma}

\begin{proof}
In every orientation of a $\pZ$, each cell has at most one vertical and at most one horizontal neighbour in the piece. We first show: \emph{($\star$) if $Q$ is a state of a $\pZ$ on unfilled cells with a cell in $R$, then $Q\subseteq R\cup\{z\}$.} Otherwise take a path inside $Q$ from a cell of $R$ to a cell outside $R\cup\{z\}$, and the last cell of $R$ on it. The next cell is unfilled, adjacent to a cell of $R$ and not in $R$, so it is $z$, and the cell after it is in $Q$ and outside $R$. The two neighbours of $z$ on the path are in $Q$ and are vertical, since the horizontal neighbours of $z$ are filled. So $z$ has two vertical neighbours in $Q$, which is impossible.

(i) and (ii). Let a legal move take $P$ with $P\cap R=\emptyset$ to $P'$ with $P'\cap R\ne\emptyset$. By ($\star$), $P'\subseteq R\cup\{z\}$, so $P\cap P'\subseteq\{z\}$. But a translation of a $\pZ$ by one cell, and a turn of a $\pZ$ under \Rd{ROT-INST} or \Rd{ROT-BOX}, always keeps at least one cell, and when it keeps exactly one, that cell has a horizontal neighbour in $P$ or in $P'$. Indeed, the vertical $\pZ$ shares two cells with its translate one row down and one cell (the upper cell of its left column or the lower cell of its right column, each with a horizontal neighbour in the piece) with its translates one column left or right; the horizontal $\pZ$ shares two cells with its translates one column left or right and one cell with its translate one row down (the left cell of its lower pair, whose right neighbour is in the piece). Every quarter turn of a $\pZ$ under \Rd{ROT-INST} keeps the centre and one further cell, and under \Rd{ROT-BOX} the two shapes of the $\pZ$ in its $3\times3$ box share two cells. In each case $P\cap P'=\{z\}$ is impossible, as the horizontal neighbours of $z$ are filled. An entry state lies above the board and $R$ does not, so by induction over the moves no reachable state of a $\pZ$ meets $R$. An exhaustive local enumeration confirms (i) and (ii) (Appendix~\ref{app:checks}).

(iii). Every reachable state lies in the component of $U(B)$ that contains the region above the board, since translations move by one cell and turns obey item~(2) of Definition~\ref{def:reas}. Suppose a reachable state $Q$ of a $\pZ$ has a cell in $R$. By ($\star$), $Q\subseteq R\cup\{z\}$, so $Q$ has at least three cells in $R$; as a $\pZ$ has at most two cells in any column, one of them, $u$, lies outside the column of $z$. Let $S$ be the component of $U(B)\setminus\{z\}$ that contains $u$. Its cells lie in $R$, so it has no cell above row $r$. The component of $U(B)$ that contains $Q$ contains the region above the board and $S$, and every path between them passes $z$; so $z$ is a choke and $S$ is a sealed side of $z$, and $Q$ has the cell $u$ in $S$ outside the column of $z$, against \Rd{SQ-REACH}. Under \Rd{SQ-STEP}, take the first state on the way to $Q$ that has a cell in $R$. By~(i) it follows a turn from a state with no cell in $R$, and the same argument gives it a cell of a sealed side outside the column of $z$, which \Rd{SQ-STEP} forbids for that turn.
\end{proof}

\subsection{The construction}\label{sec:colcons}

Let $P=(a_1,\dots,a_{3s};T)$ be an instance of 3-Partition with all $a_i\ge1$. The board has $7$ columns and $H$ rows, with rows chosen as follows: $b_1=2$, $e_i=b_i+2a_i+2$, $b_{i+1}=e_i+6$; $H$ is the least multiple of $4$ with $H\ge e_{3s}+10$, and $m=(H-2)/2$. The unfilled cells are the following, and every other cell is filled (so column $6$ is filled entirely):
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item the \emph{corridor}: $(1,y)$ for $1\le y\le H$, $(2,y)$ for $2\le y\le H$, and the \emph{notch} $(3,H)$;
\item for each $i$, \emph{bucket} $i$: the \emph{shaft}, $(4,y)$ for $b_i\le y\le e_i$ and $(5,y)$ for $b_i+2\le y\le e_i$, and the \emph{top} $E_i=\{3,4,5\}\times\{e_i+1,\dots,e_i+4\}$, whose cells in column $3$ form the \emph{gap};
\item the \emph{alley}: $(7,y)$ for $1\le y\le H$.
\end{itemize}
Row $e_i+5=b_{i+1}-1$ (the \emph{ceiling} of bucket $i$) is filled in columns $3$--$5$, and column $3$ is filled outside the gaps and the notch, so a bucket touches no unfilled cell outside it except the corridor cells next to its gap. The corridor and the alley follow ACD's $8$-column board \cite[\S4]{acd20}, whose corridor is also two cells wide; their alley is opened by a $\pT$-lock, which ours does not need because no $\pI$ arrives before phase~4. The cells $(4,e_i-1),(5,e_i-1),(4,e_i),(5,e_i)$ form the \emph{slot} of bucket $i$. The intended pieces of bucket $i$ (with $b=b_i$, $a=a_i$, $e=e_i$; Figure~\ref{fig:cols}) are:
\begin{itemize}[leftmargin=*,nosep]
\item $\pJ$ on $(4,b),(4,b+1),(4,b+2),(5,b+2)$;
\item $\pO_k$ on rows $b+1+2k$, $b+2+2k$ of columns $4,5$, for $k=1,\dots,a$ (so $\pO_a$ fills the slot);
\item $\pL_0$, an $\pL$ on $(3,e+1),(4,e+1),(5,e+1),(5,e+2)$;
\item $\pS$ on $(3,e+2),(4,e+2),(4,e+3),(5,e+3)$;
\item $\pL_F$, an $\pL$ on $(3,e+3),(3,e+4),(4,e+4),(5,e+4)$.
\end{itemize}
The intended pieces of the corridor are the $\pZ_k$ on $(1,2k-1),(1,2k),(2,2k),(2,2k+1)$ for $k=1,\dots,m$, and then an $\pL$ on $(1,H-1),(1,H),(2,H),(3,H)$. The instance $G_7(P)$ consists of this board and the sequence, in four phases,
\[
\text{1: } (\pJ^3\,\pO^T\,\pL^3)^s,\qquad \text{2: } \pS^{3s}\,\pL^{3s},\qquad \text{3: } \pZ^m\,\pL,\qquad \text{4: } \pI^{H/4}.
\]
A bucket has $(2a+3)+(2a+1)+12=4(a+4)$ cells and receives $\pJ$, $a$ pieces $\pO$, $\pL_0$, $\pS$ and $\pL_F$; the corridor has $2H=4(m+1)$ cells. So the pieces of phases~1--2 have the total area of the buckets, and those of phase~3 the area of the corridor. Every row has an unfilled cell (in the alley) and a filled one (in column $6$), so the board has no full and no empty row, and its size is polynomial in $sT$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.16cm,y=0.16cm]
\begin{scope}
\WallsBoardSeven
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (7,40);
\draw[line width=0.5pt] (0,0) rectangle (7,40);
\node[left,font=\tiny] at (0,0.5) {$1$};
\node[left,font=\tiny] at (0,39.5) {$40$};
\node[font=\scriptsize] at (3.5,-2.2) {(a)};
\end{scope}
\begin{scope}[shift={(11,0)}]
\WallsBoardSeven
\fill[cJ] (3,1) rectangle +(1,1) (3,2) rectangle +(1,1) (3,3) rectangle +(1,1) (3,11) rectangle +(1,1) (3,12)
rectangle +(1,1) (3,13) rectangle +(1,1) (3,23) rectangle +(1,1) (3,24) rectangle +(1,1) (3,25) rectangle +(1,1) (4,3)
rectangle +(1,1) (4,13) rectangle +(1,1) (4,25) rectangle +(1,1);
\fill[cL] (0,38) rectangle +(1,1) (0,39) rectangle +(1,1) (1,39) rectangle +(1,1) (2,6) rectangle +(1,1) (2,8)
rectangle +(1,1) (2,9) rectangle +(1,1) (2,18) rectangle +(1,1) (2,20) rectangle +(1,1) (2,21) rectangle +(1,1) (2,28)
rectangle +(1,1) (2,30) rectangle +(1,1) (2,31) rectangle +(1,1) (2,39) rectangle +(1,1) (3,6) rectangle +(1,1) (3,9)
rectangle +(1,1) (3,18) rectangle +(1,1) (3,21) rectangle +(1,1) (3,28) rectangle +(1,1) (3,31) rectangle +(1,1) (4,6)
rectangle +(1,1) (4,7) rectangle +(1,1) (4,9) rectangle +(1,1) (4,18) rectangle +(1,1) (4,19) rectangle +(1,1) (4,21)
rectangle +(1,1) (4,28) rectangle +(1,1) (4,29) rectangle +(1,1) (4,31) rectangle +(1,1);
\fill[cO] (3,4) rectangle +(1,1) (3,5) rectangle +(1,1) (3,14) rectangle +(1,1) (3,15) rectangle +(1,1) (3,16)
rectangle +(1,1) (3,17) rectangle +(1,1) (3,26) rectangle +(1,1) (3,27) rectangle +(1,1) (4,4) rectangle +(1,1) (4,5)
rectangle +(1,1) (4,14) rectangle +(1,1) (4,15) rectangle +(1,1) (4,16) rectangle +(1,1) (4,17) rectangle +(1,1)
(4,26) rectangle +(1,1) (4,27) rectangle +(1,1);
\fill[cS] (2,7) rectangle +(1,1) (2,19) rectangle +(1,1) (2,29) rectangle +(1,1) (3,7) rectangle +(1,1) (3,8)
rectangle +(1,1) (3,19) rectangle +(1,1) (3,20) rectangle +(1,1) (3,29) rectangle +(1,1) (3,30) rectangle +(1,1) (4,8)
rectangle +(1,1) (4,20) rectangle +(1,1) (4,30) rectangle +(1,1);
\fill[cZ] (0,0) rectangle +(1,38) (1,1) rectangle +(1,38);
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (7,40);
\draw[line width=0.45pt] (0,0)--(0,1) (0,0)--(1,0) (0,1)--(0,2) (0,2)--(0,3) (0,2)--(1,2) (0,3)--(0,4) (0,4)--(0,5)
(0,4)--(1,4) (0,5)--(0,6) (0,6)--(0,7) (0,6)--(1,6) (0,7)--(0,8) (0,8)--(0,9) (0,8)--(1,8) (0,9)--(0,10)
(0,10)--(0,11) (0,10)--(1,10) (0,11)--(0,12) (0,12)--(0,13) (0,12)--(1,12) (0,13)--(0,14) (0,14)--(0,15)
(0,14)--(1,14) (0,15)--(0,16) (0,16)--(0,17) (0,16)--(1,16) (0,17)--(0,18) (0,18)--(0,19) (0,18)--(1,18)
(0,19)--(0,20) (0,20)--(0,21) (0,20)--(1,20) (0,21)--(0,22) (0,22)--(0,23) (0,22)--(1,22) (0,23)--(0,24)
(0,24)--(0,25) (0,24)--(1,24) (0,25)--(0,26) (0,26)--(0,27) (0,26)--(1,26) (0,27)--(0,28) (0,28)--(0,29)
(0,28)--(1,28) (0,29)--(0,30) (0,30)--(0,31) (0,30)--(1,30) (0,31)--(0,32) (0,32)--(0,33) (0,32)--(1,32)
(0,33)--(0,34) (0,34)--(0,35) (0,34)--(1,34) (0,35)--(0,36) (0,36)--(0,37) (0,36)--(1,36) (0,37)--(0,38)
(0,38)--(0,39) (0,38)--(1,38) (0,39)--(0,40) (0,40)--(1,40) (1,0)--(1,1) (1,1)--(2,1) (1,2)--(1,3) (1,3)--(2,3)
(1,4)--(1,5) (1,5)--(2,5) (1,6)--(1,7) (1,7)--(2,7) (1,8)--(1,9) (1,9)--(2,9) (1,10)--(1,11) (1,11)--(2,11)
(1,12)--(1,13) (1,13)--(2,13) (1,14)--(1,15) (1,15)--(2,15) (1,16)--(1,17) (1,17)--(2,17) (1,18)--(1,19)
(1,19)--(2,19) (1,20)--(1,21) (1,21)--(2,21) (1,22)--(1,23) (1,23)--(2,23) (1,24)--(1,25) (1,25)--(2,25)
(1,26)--(1,27) (1,27)--(2,27) (1,28)--(1,29) (1,29)--(2,29) (1,30)--(1,31) (1,31)--(2,31) (1,32)--(1,33)
(1,33)--(2,33) (1,34)--(1,35) (1,35)--(2,35) (1,36)--(1,37) (1,37)--(2,37) (1,38)--(1,39) (1,39)--(2,39)
(1,40)--(2,40) (2,1)--(2,2) (2,2)--(2,3) (2,3)--(2,4) (2,4)--(2,5) (2,5)--(2,6) (2,6)--(2,7) (2,6)--(3,6) (2,7)--(2,8)
(2,7)--(3,7) (2,8)--(2,9) (2,8)--(3,8) (2,9)--(2,10) (2,10)--(2,11) (2,10)--(3,10) (2,11)--(2,12) (2,12)--(2,13)
(2,13)--(2,14) (2,14)--(2,15) (2,15)--(2,16) (2,16)--(2,17) (2,17)--(2,18) (2,18)--(2,19) (2,18)--(3,18)
(2,19)--(2,20) (2,19)--(3,19) (2,20)--(2,21) (2,20)--(3,20) (2,21)--(2,22) (2,22)--(2,23) (2,22)--(3,22)
(2,23)--(2,24) (2,24)--(2,25) (2,25)--(2,26) (2,26)--(2,27) (2,27)--(2,28) (2,28)--(2,29) (2,28)--(3,28)
(2,29)--(2,30) (2,29)--(3,29) (2,30)--(2,31) (2,30)--(3,30) (2,31)--(2,32) (2,32)--(2,33) (2,32)--(3,32)
(2,33)--(2,34) (2,34)--(2,35) (2,35)--(2,36) (2,36)--(2,37) (2,37)--(2,38) (2,38)--(2,39) (2,39)--(3,39)
(2,40)--(3,40) (3,1)--(3,2) (3,1)--(4,1) (3,2)--(3,3) (3,3)--(3,4) (3,4)--(3,5) (3,4)--(4,4) (3,5)--(3,6) (3,6)--(4,6)
(3,7)--(4,7) (3,8)--(3,9) (3,9)--(4,9) (3,10)--(4,10) (3,11)--(3,12) (3,11)--(4,11) (3,12)--(3,13) (3,13)--(3,14)
(3,14)--(3,15) (3,14)--(4,14) (3,15)--(3,16) (3,16)--(3,17) (3,16)--(4,16) (3,17)--(3,18) (3,18)--(4,18)
(3,19)--(4,19) (3,20)--(3,21) (3,21)--(4,21) (3,22)--(4,22) (3,23)--(3,24) (3,23)--(4,23) (3,24)--(3,25)
(3,25)--(3,26) (3,26)--(3,27) (3,26)--(4,26) (3,27)--(3,28) (3,28)--(4,28) (3,29)--(4,29) (3,30)--(3,31)
(3,31)--(4,31) (3,32)--(4,32) (3,39)--(3,40) (4,1)--(4,2) (4,2)--(4,3) (4,3)--(5,3) (4,4)--(5,4) (4,6)--(5,6)
(4,7)--(4,8) (4,8)--(5,8) (4,9)--(5,9) (4,10)--(5,10) (4,11)--(4,12) (4,12)--(4,13) (4,13)--(5,13) (4,14)--(5,14)
(4,16)--(5,16) (4,18)--(5,18) (4,19)--(4,20) (4,20)--(5,20) (4,21)--(5,21) (4,22)--(5,22) (4,23)--(4,24)
(4,24)--(4,25) (4,25)--(5,25) (4,26)--(5,26) (4,28)--(5,28) (4,29)--(4,30) (4,30)--(5,30) (4,31)--(5,31)
(4,32)--(5,32) (5,3)--(5,4) (5,4)--(5,5) (5,5)--(5,6) (5,6)--(5,7) (5,7)--(5,8) (5,8)--(5,9) (5,9)--(5,10)
(5,13)--(5,14) (5,14)--(5,15) (5,15)--(5,16) (5,16)--(5,17) (5,17)--(5,18) (5,18)--(5,19) (5,19)--(5,20)
(5,20)--(5,21) (5,21)--(5,22) (5,25)--(5,26) (5,26)--(5,27) (5,27)--(5,28) (5,28)--(5,29) (5,29)--(5,30)
(5,30)--(5,31) (5,31)--(5,32);
\draw[line width=0.5pt] (0,0) rectangle (7,40);
\node[font=\scriptsize] at (3.5,-2.2) {(b)};
\end{scope}
\begin{scope}[shift={(25,10)},x=0.36cm,y=0.36cm]
\WallsBucketSeven
\draw[gray!60,line width=0.15pt,step=1] (0,0) grid (7,11);
\draw[line width=0.6pt] (0,0) rectangle (7,11);
\foreach \y/\l in {1/b{-}1,2/b,3/b{+}1,4/b{+}2,5/e{-}1,6/e,7/e{+}1,8/e{+}2,9/e{+}3,10/e{+}4,11/e{+}5}
  \node[left,font=\tiny] at (0,\y-0.5) {$\l$};
\foreach \c in {1,...,7} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3.5,-1.6) {(c)};
\end{scope}
\begin{scope}[shift={(43,10)},x=0.36cm,y=0.36cm]
\WallsBucketSeven
\fill[cJ] (3,1) rectangle +(1,1) (3,2) rectangle +(1,1) (3,3) rectangle +(1,1) (4,3) rectangle +(1,1);
\fill[cL] (2,6) rectangle +(1,1) (2,8) rectangle +(1,1) (2,9) rectangle +(1,1) (3,6) rectangle +(1,1) (3,9) rectangle
+(1,1) (4,6) rectangle +(1,1) (4,7) rectangle +(1,1) (4,9) rectangle +(1,1);
\fill[cO] (3,4) rectangle +(1,1) (3,5) rectangle +(1,1) (4,4) rectangle +(1,1) (4,5) rectangle +(1,1);
\fill[cS] (2,7) rectangle +(1,1) (3,7) rectangle +(1,1) (3,8) rectangle +(1,1) (4,8) rectangle +(1,1);
\draw[gray!60,line width=0.15pt,step=1] (0,0) grid (7,11);
\draw[line width=0.7pt] (2,6)--(2,7) (2,6)--(3,6) (2,7)--(2,8) (2,7)--(3,7) (2,8)--(2,9) (2,8)--(3,8) (2,9)--(2,10)
(2,10)--(3,10) (3,1)--(3,2) (3,1)--(4,1) (3,2)--(3,3) (3,3)--(3,4) (3,4)--(3,5) (3,4)--(4,4) (3,5)--(3,6) (3,6)--(4,6)
(3,7)--(4,7) (3,8)--(3,9) (3,9)--(4,9) (3,10)--(4,10) (4,1)--(4,2) (4,2)--(4,3) (4,3)--(5,3) (4,4)--(5,4) (4,6)--(5,6)
(4,7)--(4,8) (4,8)--(5,8) (4,9)--(5,9) (4,10)--(5,10) (5,3)--(5,4) (5,4)--(5,5) (5,5)--(5,6) (5,6)--(5,7) (5,7)--(5,8)
(5,8)--(5,9) (5,9)--(5,10);
\path[font=\scriptsize\sffamily] (2.5,6.5) node {L} (2.5,7.5) node {S} (2.5,8.5) node {L} (2.5,9.5) node {L} (3.5,1.5)
node {J} (3.5,2.5) node {J} (3.5,3.5) node {J} (3.5,4.5) node {O} (3.5,5.5) node {O} (3.5,6.5) node {L} (3.5,7.5) node
{S} (3.5,8.5) node {S} (3.5,9.5) node {L} (4.5,3.5) node {J} (4.5,4.5) node {O} (4.5,5.5) node {O} (4.5,6.5) node {L}
(4.5,7.5) node {L} (4.5,8.5) node {S} (4.5,9.5) node {L};
\draw[line width=0.6pt] (0,0) rectangle (7,11);
\foreach \c in {1,...,7} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3.5,-1.6) {(d)};
\end{scope}
\begin{scope}[shift={(43,10)},x=0.36cm,y=0.36cm]
\node[right,font=\scriptsize] at (7.3,10.5) {ceiling};
\node[right,font=\scriptsize,align=left] at (7.3,8.5) {top $E$ (its\\column $3$:\\the gap)};
\node[right,font=\scriptsize] at (7.3,5) {slot};
\node[right,font=\scriptsize] at (7.3,2.5) {shaft};
\draw[line width=0.4pt] (7.15,6.05) -- (7.25,6.05) -- (7.25,9.95) -- (7.15,9.95);
\draw[line width=0.4pt] (7.15,4.05) -- (7.25,4.05) -- (7.25,5.95) -- (7.15,5.95);
\draw[line width=0.4pt] (7.15,1.05) -- (7.25,1.05) -- (7.25,3.95) -- (7.15,3.95);
\end{scope}
\end{tikzpicture}
\caption{The $7$-column construction. (a) The board of $G_7(P)$ for $(a_1,a_2,a_3)=(1,2,1)$, $T=4$ ($H=40$; buckets at $(b_i,e_i)=(2,6),(12,18),(24,28)$); the corridor is in columns $1$--$2$ with the notch at $(3,40)$, the buckets in columns $3$--$5$, and the alley in column $7$. (b) The same board after phases~1--3 of the intended play: $\pJ$, $\pO$, $\pL_0$, $\pS$, $\pL_F$ in each bucket, the $\pZ$'s and the final $\pL$ in the corridor; the $\pI$'s of phase~4 then clear four rows each. (c) One bucket with $a=1$ and its rows. (d) Its intended fill.}\label{fig:cols}
\end{figure}

\subsection{Completeness}\label{sec:colcomp}

\begin{proof}[Proof of Proposition~\ref{prop:colcomp}]
Let $S_1,\dots,S_s$ be triples with sum $T$. In window $j$ of phase~1, the $\pJ$'s go to the three buckets of $S_j$, then their $\pO$'s, then their $\pL_0$'s. Phase~2 places the $\pS$ of every bucket, then the $\pL_F$ of every bucket. Phase~3 places $\pZ_1,\dots,\pZ_m$ and the final $\pL$, and phase~4 the $\pI$'s.

During phases~1--2 the corridor is empty. Each piece of these phases is lowered straight down columns $1$--$2$ to the cells of Table~\ref{tab:maneuvers} (relative to the row $e$ of its bucket), makes the listed moves, and drops until it locks. Under both models a move is legal exactly when the new cells are unfilled cells of the board or cells above it. The moves use only corridor cells, the bucket's gap and top, and, for $\pJ$ and $\pO$, its shaft. When the bucket's $\pJ$ and $\pO$'s arrive, the shaft above the previous pieces and the top are empty; when $\pL_0$ arrives, the slot holds $\pO_a$ (as $a\ge1$) and the top is empty; then the top holds $\pL_0$ when $\pS$ arrives, and $\pL_0,\pS$ when $\pL_F$ arrives. So every cell named in the table is in the same state, relative to $e$, in every instance, and the moves are checked directly. For example, under \Rd{ROT-INST} the $\pL_0$ moves right through the gap to $(3,e+3),(4,e+1),(4,e+2),(4,e+3)$, turns clockwise about its centre $(4,e+2)$ to $(3,e+2),(4,e+2),(5,e+2),(5,e+3)$, and drops onto the slot and the wall cell $(3,e)$. The $\pJ$ moves right to $(4,e+1),(4,e+2),(4,e+3),(5,e+3)$ and drops down the shaft until it rests on row $b-1$ and on $(5,b+1)$; each $\pO$ drops onto the previous piece.

In phase~3 every bucket is full. Each $\pZ_k$ (vertical, right column higher) is lowered straight down columns $1$--$2$ and rests on the floor and the filled cell $(2,1)$, or on $\pZ_{k-1}$; the final $\pL$ (three cells in row $H$ and the fourth below the left one) is lowered onto $\pZ_m$ and the wall cell $(3,H-1)$, filling the notch. After phase~3 every row is full except its alley cell, and no row has cleared (the alley is still empty). In phase~4 each $\pI$ is lowered vertically into column $7$ to rows $1$--$4$ and clears four rows; after $H/4$ of them the board is empty. No piece locks with a cell above row $H$.
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
model & piece & cells after the descent in columns $1$--$2$ & then\\
\midrule
both & $\pJ$ & $(1,e+1),(1,e+2),(1,e+3),(2,e+3)$ & $\mathsf{R},\mathsf{R},\mathsf{R}$\\
both & $\pO$ & $(1,e+1),(2,e+1),(1,e+2),(2,e+2)$ & $\mathsf{R},\mathsf{R},\mathsf{R}$\\
\Rd{ROT-INST} & $\pL_0$ & $(1,e+3),(2,e+1),(2,e+2),(2,e+3)$ & $\mathsf{R},\mathsf{R},\mathsf{CW}$\\
\Rd{ROT-INST} & $\pS$ & $(1,e+3),(1,e+4),(2,e+2),(2,e+3)$ & $\mathsf{R},\mathsf{R},\mathsf{CCW}$\\
\Rd{ROT-INST} & $\pL_F$ & $(1,e+5),(2,e+3),(2,e+4),(2,e+5)$ & $\mathsf{CCW},\mathsf{R},\mathsf{R}$\\
\Rd{ROT-BOX} & $\pL_0$ & $(1,e+1),(1,e+2),(1,e+3),(2,e+1)$ & $\mathsf{R},\mathsf{R},\mathsf{CCW}$\\
\Rd{ROT-BOX} & $\pS$ & $(1,e+3),(1,e+4),(2,e+2),(2,e+3)$ & $\mathsf{R},\mathsf{R},\mathsf{CW}$\\
\Rd{ROT-BOX} & $\pL_F$ & $(1,e+2),(1,e+3),(1,e+4),(2,e+2)$ & $\mathsf{CW},\mathsf{R},\mathsf{R}$\\
\bottomrule
\end{tabular}
\caption{The moves of phases~1--2 in the bucket with top rows $e+1,\dots,e+4$. After the listed moves the piece drops until it locks. Under \Rd{ROT-INST} a turn is about the centre of Section~\ref{sec:rot}; under \Rd{ROT-BOX} the $3\times3$ box of the turn is columns $3$--$5$ (rows $e+1,\dots,e+3$ for $\pL_0$, $e+2,\dots,e+4$ for $\pS$) or columns $1$--$3$, rows $e+2,\dots,e+4$ (for $\pL_F$).}\label{tab:maneuvers}
\end{table}

\subsection{Soundness}\label{sec:colsound}

In this subsection the rotation model satisfies the no-jump condition and the $\pZ$-choke condition, and we fix a play of $G_7(P)$ that places every piece of phases~1--3 without loss. As in the proof of Theorem~\ref{thm:rows}, a yes-instance of any of the four problems has such a play: the board has filled cells, and no row clears before an $\pI$ locks, by the next lemma.

\begin{lemma}[alley]\label{lem:alley}
Before the first $\pI$ locks no row clears, and the pieces of phases~1--3 tile the union of the corridor and the buckets exactly.
\end{lemma}

\begin{proof}
The neighbours of an alley cell outside column $7$ are filled (column $6$ and the right wall), so a piece with an alley cell and no cell above the board lies in column $7$ and is an $\pI$. Hence every row keeps an unfilled alley cell before the first $\pI$. The pieces lie in the board (\Rd{LOSS-PLO}), are disjoint, avoid the alley, and have the total area of the other unfilled cells.
\end{proof}

\begin{lemma}[corridor bottom]\label{lem:corrbottom}
In this tiling the cells $(1,1)$ and $(2,2)$ are covered by one piece, the $\pZ$ on $(1,1),(1,2),(2,2),(2,3)$.
\end{lemma}

\begin{proof}
The letters of phases~1--3 are $\pJ,\pO,\pL,\pS,\pZ$. The cell $(1,1)$ has the single unfilled neighbour $(1,2)$. The piece covering it continues to $(2,2)$ and $(2,3)$, the $\pZ$; or to $(1,3)$ and $(2,3)$, a $\pJ$, which encloses $(2,2)$ between itself, the filled $(2,1)$ and the wall cell $(3,2)$, so that $(2,2)$ is never covered; or it would be an $\pI$ or a $\pT$.
\end{proof}

\begin{lemma}[corridor lemma]\label{lem:corridor}
No piece of phases~1--2 has a cell in the corridor.
\end{lemma}

\begin{proof}
Suppose one has, and let $P$ be the first piece of the play with a corridor cell. Its letter is $\pJ$, $\pO$, $\pL$ or $\pS$, and when it locks the corridor is unfilled and all earlier pieces lie in buckets. $P$ cannot move down, so some cell $c$ of $P$ lies directly above a filled cell or the floor, not of $P$.

(a) $c$ is a corridor cell other than the notch. Every corridor cell lies directly above a corridor cell, except $(1,1)$ (above the floor) and $(2,2)$ (above the filled $(2,1)$). So $P$ covers $(1,1)$ or $(2,2)$, and by Lemma~\ref{lem:corrbottom} it is a $\pZ$, a contradiction.

(b) $c$ is the notch $(3,H)$. The cell $(3,H-1)$ below it is filled, and inside the board $(3,H)$ has the single unfilled neighbour $(2,H)$. The placements of $\pJ$, $\pO$, $\pL$, $\pS$ inside the board through the notch are three: the $\pL$ on $(1,H-1),(1,H),(2,H),(3,H)$ and the $\pS$ on $(1,H-1),(2,H-1),(2,H),(3,H)$ leave no unfilled path from the region above the board to the corridor below row $H-1$; the $\pJ$ on $(2,H-2),(2,H-1),(2,H),(3,H)$ leaves only paths through $(1,H)$, whose horizontal neighbours $(0,H)$ (a wall) and $(2,H)$ (a cell of $P$) are filled.

(c) Otherwise $c$ is a cell of a bucket, and $P$ lies in the corridor and that bucket, so it contains a gap cell and lies in rows $e-2,\dots,e+7$. Each earlier piece of the bucket was placed on unfilled cells joined to the corridor and could not move down. An exhaustive enumeration (Appendix~\ref{app:checks}) treats all $a$ at once: it generates a superset of the states that such placements produce in rows $e-1,\dots,e+4$ of the bucket ($1889$ states; the shaft rows below are treated as arbitrary), and for each state every placement $P$ of a $\pJ$, $\pO$, $\pL$ or $\pS$ that meets the corridor, lies in the corridor and the bucket, and rests on a filled cell outside the corridor ($16\,546$ cases). In $7365$ cases no path of unfilled cells joins the corridor above $P$ to the corridor below it; in the other $9181$ all such paths pass one unfilled cell $z=(1,y)$, whose horizontal neighbours $(0,y)$ (a wall) and $(2,y)$ (a cell of $P$) are filled. Exact enumerations for $a=1,2,3$ agree, and their states in rows $e-1,\dots,e+4$ are among the $1889$.

In cases (b) and (c), $P$ lies in rows $\ge4$, since the first gap starts at row $e_1+1\ge7$. The other buckets attach to the corridor wholly above or wholly below $P$ and are dead ends, and the alley is separate, so the unfilled corridor cells below $P$, among them $(1,1)$ and $(2,2)$, are joined to the region above the board only through the corridor next to $P$. So after $P$ locks, either $(1,1)$ lies in a component of $U(B)$ with no cell above the board, or every path from $(1,1)$ to that region passes the single cell $z=(1,y)$, whose horizontal neighbours are filled; in the second case let $R$ be the component of $U(B)\setminus\{z\}$ that contains $(1,1)$. Filled cells are not removed before the first $\pI$ (Lemma~\ref{lem:alley}), so on every later board the cells of $R$ that are still unfilled form a set $R'$ with the property of Definition~\ref{def:zchoke} (or are cut off from the region above the board, if $z$ has been filled). Later pieces may enter $R$: by translations alone a $\pJ$ or $\pL$ can put one cell into column $1$ below $z$, and some rotation models let other pieces through. This only shrinks $R'$. By Lemma~\ref{lem:corrbottom} the piece that covers $(1,1)$ is the $\pZ$ of phase~3 on $(1,1),(1,2),(2,2),(2,3)$, so $(1,1)\in R'$ when that $\pZ$ locks, and its lock state is reachable and meets $R'$. This contradicts the no-jump condition (by Lemma~\ref{lem:admissible}, if $(1,1)$ is cut off) or the $\pZ$-choke condition.
\end{proof}

By Lemmas~\ref{lem:alley} and~\ref{lem:corridor}, the pieces of phases~1--2 lie in the buckets and have their total area, and distinct buckets are not adjacent. Hence \emph{each bucket is tiled exactly by pieces of phases~1--2, each placed on unfilled cells that are joined to the corridor through unfilled cells of that bucket, and unable to move down}: by Lemma~\ref{lem:admissible} the cells of a piece are joined to the region above the board, and since the corridor stays unfilled in phases~1--2, such a path leaves the bucket through its gap. Fix a bucket with numbers $b$, $a$, $e$.

\begin{lemma}[bottom]\label{lem:colbottom}
The cell $(4,b)$ is covered by the intended $\pJ$. Hence every bucket contains exactly one $\pJ$, this one.
\end{lemma}

\begin{proof}
$(4,b)$ has the single unfilled neighbour $(4,b+1)$, which has the single further unfilled neighbour $(4,b+2)$. The fourth cell is $(4,b+3)$, an $\pI$, or $(5,b+2)$, the $\pJ$; $(3,b+2)$ is a wall cell. There are $3s$ pieces $\pJ$ and $3s$ buckets.
\end{proof}

Call $f$ a \emph{flat frontier} if the shaft cells in rows $<f$ are exactly the shaft cells covered by pieces that lie in rows $<f$. By Lemma~\ref{lem:colbottom}, $f=b+3$ is one.

\begin{lemma}[shaft step]\label{lem:shaftstep}
Let $f$ be a flat frontier with $f+2\le e$, so that $(3,f),(3,f+1),(3,f+2)$ are wall cells. The piece covering $(5,f)$ is the $\pO$ on rows $f,f+1$, and the next flat frontier is $f+2$; or it is the $\pL$ on $(4,f),(5,f),(4,f+1),(4,f+2)$, the cells $(5,f+1),(5,f+2),(5,f+3),(4,f+3)$ form a second $\pL$, and the next flat frontier is $f+4$.
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:roofstep} with the bottom row, the middle row and the roof replaced by columns $5$, $4$ and $3$. If the piece $P$ covering $(5,f)$ does not contain $(4,f)$, it contains $(5,f+1)$, and the piece covering $(4,f)$ contains $(4,f+1)$ and $(4,f+2)$, and its fourth cell is $(4,f+3)$, an $\pI$, or $(5,f+2)$, a second $\pJ$. If $P$ contains $(4,f)$ and $(5,f)$, it is the $\pO$, that $\pL$, or the $\pJ$ on column $5$; the horizontal $\pS$ and $\pZ$ would need column $6$ or the wall cell $(3,f+1)$. After that $\pL$, the cells $(5,f+1),(5,f+2)$ force $(5,f+3)$, and then $(5,f+4)$, an $\pI$, or $(4,f+3)$, an $\pL$.
\end{proof}

\begin{lemma}[top]\label{lem:top}
Let $R$ be the slot together with the top $E$ (rows $e-1,\dots,e+4$).
\begin{enumerate}[label=(\roman*),nosep]
\item Every tiling of $R$, and every tiling of $E$, by pieces $\pO$, $\pL$, $\pS$ contains exactly two pieces $\pL$.
\item $R$ has exactly one such tiling with one $\pO$, the intended one ($\pO_a,\pL_0,\pS,\pL_F$), and two with two $\pO$'s.
\item In the intended tiling, the pieces can only be placed in the order $\pO_a,\pL_0,\pS,\pL_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (ii) are an enumeration of the tilings of these regions of $16$ and $12$ cells (Appendix~\ref{app:checks}). Each region has exactly three tilings: in $R$, the slot always holds an $\pO$, and $E$ holds either $\pL_0,\pS,\pL_F$ or an $\pO$ and two $\pL$'s, in two ways. (iii) $\pL_0$ covers the three cells of row $e+1$, so after it the slot is not joined to the corridor: $\pO_a$ comes before $\pL_0$. Every cell directly below a cell of $\pS$ and not in $\pS$ belongs to $\pL_0$, namely $(3,e+1),(4,e+1),(5,e+2)$, so $\pS$ can lock only after $\pL_0$; likewise every such cell below $\pL_F$ belongs to $\pS$, namely $(3,e+2),(4,e+3),(5,e+3)$.
\end{proof}

\begin{lemma}[bucket word]\label{lem:colword}
Every bucket receives, in this order, its $\pJ$, the pieces $\pO_1,\dots,\pO_a$, $\pL_0$, $\pS$ and $\pL_F$, on the cells of the intended fill. Its $\pJ$, its $\pO$'s and $\pL_0$ belong to phase~1, and $\pS$ and $\pL_F$ to phase~2.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:shaftstep} from $f=b+3$ while $f\le e-2$. All flat frontiers have the parity of $b+3$, as has $e-1$, so the process ends at the flat frontier $e-1$, where $R$ remains, or at $e+1$, if an $\pL$-pair started at $e-3$, where $E$ remains. By Lemma~\ref{lem:top}(i) the bucket contains $2+2p$ pieces $\pL$, where $p$ is its number of $\pL$-pairs. Phases~1--2 contain $6s$ pieces $\pL$ and there are $3s$ buckets, so no bucket has an $\pL$-pair: the shaft below the slot holds $\pO_1,\dots,\pO_{a-1}$, and $R$ is tiled with one or two $\pO$'s. So every bucket holds at least $a$ pieces $\pO$; there are $sT=\sum_ia_i$ of them, so $R$ holds exactly one, and Lemma~\ref{lem:top}(ii) gives the intended tiling. Order: each $\pO_k$, and the top row of the $\pJ$, spans both shaft columns, so the cells below it are cut off from the corridor once it is placed; hence $\pJ,\pO_1,\dots,\pO_a$ come in this order, and then $\pL_0,\pS,\pL_F$ by Lemma~\ref{lem:top}(iii). (The order of the pieces of $R$ is a legal order for $R$ alone, since the cells below the slot do not join $R$ to the corridor.) All $\pS$'s belong to phase~2 and $\pL_F$ comes after the $\pS$ of its bucket, so $\pL_F$ is an $\pL$ of phase~2; the $3s$ pieces $\pL$ of phase~1 are therefore the $\pL_0$'s of the $3s$ buckets. All $\pJ$'s and $\pO$'s belong to phase~1.
\end{proof}

\begin{lemma}[windows]\label{lem:colwindows}
The three buckets that receive their $\pJ$ in window $j$ have numbers summing to $T$, and these triples form a solution of $P$.
\end{lemma}

\begin{proof}
As for Lemma~\ref{lem:windows}, with a bucket \emph{open} from its $\pJ$ to its $\pL_0$: an $\pO$ goes to an open bucket, an $\pL$ of phase~1 goes to an open bucket that holds all its $\pO$'s, and each bucket takes one such $\pL$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cols}}\label{sec:colproof}

\begin{proof}[Proof of Proposition~\ref{prop:colsound}]
A yes-instance of any of the four problems has a play that places every piece of phases~1--3 without loss (Section~\ref{sec:colsound}), and Lemma~\ref{lem:colwindows} turns it into a solution of $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cols}]
Let $c=7$. The map $P\mapsto G_7(P)$ is polynomial for $P$ in unary, and its boards have no full and no empty row. Under \Rd{ROT-INST} and \Rd{ROT-BOX}, Proposition~\ref{prop:colcomp} shows that yes-instances map to instances on which some play clears the board with the last piece, so to yes-instances of all four problems. Both models satisfy the no-jump condition (Lemma~\ref{lem:models}) and the $\pZ$-choke condition (Lemma~\ref{lem:zchoke}), so by Proposition~\ref{prop:colsound} no-instances map to no-instances of all four problems. Membership in $\NP$ is Proposition~\ref{prop:np}. For $c>7$, fill the columns $8,\dots,c$ in every row, as ACD do for $c>8$ \cite[\S4.1.1]{acd20}: the alley keeps filled neighbours on both sides, no row becomes full or empty, and both directions hold verbatim.
\end{proof}

Theorem~\ref{thm:cols} gives $\cS,\cC\le7$ for \Rd{ROT-INST} and \Rd{ROT-BOX}; the column part of Corollary~\ref{cor:thresholds} is proved in Section~\ref{sec:sclproof}.

\begin{remark}[\Rd{ROT-SRS}]\label{rem:srs}
The intended placements of Proposition~\ref{prop:colcomp} are also reachable under \Rd{ROT-SRS}, by other moves: on the paths found by breadth-first search, $\pL_0$, $\pS$ and $\pL_F$ each turn twice, once at the top of the corridor next to the notch and once next to the gap. This rests on computer runs (one instance with $s=1$, three with $s=2$) and a locality argument: on these paths every failed kick test meets a cell that is filled in every instance at a fixed offset from $e$ or from $H$ (Appendix~\ref{app:checks}). As Proposition~\ref{prop:colsound} is not available for \Rd{ROT-SRS}, this gives no hardness result for that model.
\end{remark}

\section{Six columns: survival}\label{sec:six}

This section proves Theorem~\ref{thm:six}. The intended play uses only start orientations and the moves $\mathsf L$, $\mathsf R$, $\mathsf D$, so its completeness holds under every rotation model. Its soundness uses two properties that \Rd{ROT-INST} and \Rd{ROT-BOX} share and kicks lack (Lemmas~\ref{lem:mono} and~\ref{lem:pinched}). Coordinates are $(x,y)$ with $x$ the column, as in Section~\ref{sec:cols}.

\begin{proposition}[completeness]\label{prop:sixcomp}
If $P$ is a yes-instance of 3-Partition, the play of Section~\ref{sec:sixcomp} places every piece of $G_6(P)$, using only the moves $\mathsf L$, $\mathsf R$ and $\mathsf D$ from a chosen start orientation. It is legal under every rotation model, in particular under \Rd{ROT-INST}, \Rd{ROT-BOX}, \Rd{ROT-SRS} and every member of \Rd{ROT-REAS}.
\end{proposition}

\begin{proposition}[soundness]\label{prop:sixsound}
Under \Rd{ROT-INST} and under \Rd{ROT-BOX}: if $G_6(P)$ is a yes-instance of \Surv, then $P$ is a yes-instance of 3-Partition.
\end{proposition}

\subsection{Three facts about the model}\label{sec:sixfacts}

Besides Lemma~\ref{lem:admissible}, which says that a lock placement without loss lies inside the board on unfilled cells joined to the region above the board, the proofs use the following facts.

\begin{lemma}[no kicks]\label{lem:mono}
Under \Rd{ROT-INST} and under \Rd{ROT-BOX}, a move is legal if and only if its new cells are unfilled cells of the board or cells above it. Hence, if $B\subseteq B'$ are boards of the same size, every state that is reachable on $B'$ is reachable on $B$.
\end{lemma}

\begin{proof}
For translations this is the definition (Section~\ref{sec:board}); a turn of either model keeps the centre or the box and fails only if a new cell is filled or outside (Section~\ref{sec:rot}). The start states lie above the board and are the same on $B$ and $B'$, and every move that is legal on $B'$ is legal on $B$; induct over the moves.
\end{proof}

\begin{lemma}[top-row pit]\label{lem:pit}
Let $p$ be an unfilled cell of the top row whose two horizontal neighbours and the cell below are filled. Then no piece locks on a set of cells containing $p$ without losing.
\end{lemma}

\begin{proof}
A piece containing $p$ is connected and has other cells, so it contains the cell above $p$, which lies above the board, and its lock loses (\Rd{LOSS-PLO}).
\end{proof}

An unfilled cell of the board is \emph{pinched} if its two horizontal neighbours are filled (walls count as filled). The next lemma extends Lemma~\ref{lem:zchoke}(ii) from one pinched cell to several, and from the $\pZ$ to the $\pT$; the set $R$ may contain pinched cells.

\begin{lemma}[pinched cells]\label{lem:pinched}
Let $B$ be a board with $r$ rows, $W$ the set of its pinched cells, and $R$ a set of unfilled cells of the board, none in row $r$, such that every unfilled neighbour of a cell of $R$ lies in $R\cup W$. Under \Rd{ROT-INST} and under \Rd{ROT-BOX}, no state of a $\pZ$ and no state of a $\pT$ that is reachable on $B$ has a cell in $R$.
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{lem:zchoke}, with $W$ in place of $\{z\}$. In every orientation of a $\pZ$ or a $\pT$ the cells of the piece form a tree under adjacency, and a cell with no horizontal neighbour in the piece is a leaf of it: the cells of a $\pZ$ with two neighbours in the piece, and the middle of the bar of a $\pT$, have a horizontal neighbour in the piece. ($\star'$) \emph{If $Q$ is a state of a $\pZ$ or a $\pT$ on unfilled cells with a cell in $R$, then $Q\subseteq R\cup W$.} Otherwise take the path in the tree $Q$ from a cell of $R$ to a cell outside $R\cup W$, and the first cell $w$ on it outside $R$. It is unfilled and adjacent to a cell of $R$, so $w\in W$, and it is not the last cell of the path, so it has two neighbours in $Q$. But the horizontal neighbours of $w$ are filled, so $w$ has no horizontal neighbour in $Q$ and is a leaf of $Q$, a contradiction.

Let a legal move take a state $P$ with $P\cap R=\emptyset$ to a state $P'$ with $P'\cap R\ne\emptyset$. By ($\star'$), $P\cap P'\subseteq W$. But every translation by one cell, and every turn under \Rd{ROT-INST} or \Rd{ROT-BOX}, of a $\pZ$ or a $\pT$ keeps a cell that has a horizontal neighbour in $P$ or in $P'$; that neighbour is unfilled, so the kept cell is not pinched. Indeed, every orientation of the two pieces has two horizontally adjacent cells, so a translation left or right keeps a cell, and every kept cell has a horizontal neighbour in $P$. A translation down keeps the cells whose upper neighbour is in the piece, and inspection of the two orientations of the $\pZ$ and the four of the $\pT$ shows that one of them has a horizontal neighbour in $P$ or in $P'$. A turn under \Rd{ROT-INST} keeps the centre (Section~\ref{sec:rot}), which is a cell of the $\pZ$ with two neighbours in the piece, or the middle of the bar of the $\pT$, and so has a horizontal neighbour in the piece. Under \Rd{ROT-BOX}, inspection of the shapes of \cite[Fig.~12]{bdh04} shows that the two shapes of the $\pZ$, and any two consecutive shapes of the $\pT$, share a cell that has a horizontal neighbour in one of them. Start states lie above the board and $R$ does not, so by induction over the moves no reachable state meets $R$. An exhaustive local enumeration confirms the lemma for both pieces and both models (Appendix~\ref{app:checks}).
\end{proof}

\subsection{The construction}\label{sec:sixcons}

Let $P=(a_1,\dots,a_{3s};T)$ be an instance of 3-Partition. Replacing every $a_i$ by $2a_i$ and $T$ by $2T$ keeps yes-instances and no-instances, so we assume $a_i\ge2$; the bounds $T/4<a_i<T/2$ are not used. The board has $6$ columns and $H$ rows, with $b_1=6$, $g_i=b_i+2+4a_i$, $b_{i+1}=g_i+5$, $H$ the least even number with $H\ge g_{3s}+10$, and $m=(H-2)/2$. The unfilled cells are the following, and every other cell is filled (Figure~\ref{fig:six}):
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item the \emph{corridor}, $(1,y)$ for $1\le y\le H$ and $(2,y)$ for $2\le y\le H$, and the \emph{notch} $(3,H)$; we write $K$ for their union (in Section~\ref{sec:cols} the notch counted as part of the corridor);
\item for each $i$, with $b=b_i$ and $g=g_i$, \emph{bucket} $i$: the \emph{bottom gap} $(3,b)$, $(3,b+1)$; the cells $(4,y)$ of column~$4$ for $b\le y\le g+3$, of which those in rows $b+2,\dots,g-1$ form the \emph{shaft}; and the \emph{top gap} $(3,y)$ for $g\le y\le g+3$. The cells of columns $3$ and $4$ in rows $g,\dots,g+3$ form the \emph{top room};
\item the \emph{pit} $(5,H)$ and the \emph{holes} $(6,y)$ for $1\le y\le H-1$.
\end{itemize}
So column~$3$ is filled in rows $b_i+2,\dots,g_i-1$, row $g_i+4=b_{i+1}-1$ is filled in columns $3$--$4$, columns $3$--$4$ are filled in rows $1$--$5$ and in the rows above the last bucket except the notch, column~$5$ is filled in rows $1,\dots,H-1$, and $(4,H)$ and the \emph{lid} $(6,H)$ are filled. The holes are enclosed by column~$5$, the lid, the right wall and the floor.

The intended pieces of bucket $i$ (with $b=b_i$, $g=g_i$, $a=a_i$) are the \emph{opener} $\pO$ on $(3,b),(3,b+1),(4,b),(4,b+1)$; the \emph{fillers} $\pI_k$ on $(4,b+2+4k),\dots,(4,b+5+4k)$ for $k=0,\dots,a-1$, the last of which ends in row $g-1$; and the \emph{closers} $\pJ_1$ on $(3,g),(4,g),(4,g+1),(4,g+2)$ and $\pJ_2$ on $(3,g+1),(3,g+2),(3,g+3),(4,g+3)$. The intended pieces of $K$ are $\pZ_k$ on $(1,2k-1),(1,2k),(2,2k),(2,2k+1)$ for $k=1,\dots,m$, and then an $\pL$ on $(1,H-1),(1,H),(2,H),(3,H)$. The instance $G_6(P)$ consists of this board and the sequence, in two phases,
\[
\text{1: } (\pO^3\,\pI^T\,\pJ^6)^s,\qquad \text{2: } \pZ^m\,\pL .
\]
We call the $s$ parts $\pO^3\pI^T\pJ^6$ of phase~1 its windows. A bucket has $2+(4a+6)+4=4a+12$ cells and receives an $\pO$, $a$ pieces $\pI$ and two $\pJ$'s; $K$ has $(2H-1)+1=2H=4m+4$ cells and receives $\pZ^m\pL$. Every row has a filled cell ($(5,y)$ for $y<H$, $(4,H)$) and an unfilled one (in column~$1$), so the board has no full and no empty row, and its size is polynomial in $sT$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.3cm,y=0.3cm]
\begin{scope}
\fill[fillc] (2,0) rectangle (3,1) (2,3) rectangle (3,11) (2,15) rectangle (3,16) (3,0) rectangle (4,1) (3,15) rectangle (4,16) (4,0) rectangle (5,16);
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (6,16);
\draw[line width=0.5pt] (0,0) rectangle (6,16);
\foreach \y/\l in {0/b{-}1,1/b,2/b{+}1,3/b{+}2,10/g{-}1,11/g,14/g{+}3,15/g{+}4} \node[left,font=\tiny] at (0,\y+0.5) {$\l$};
\foreach \c in {1,...,6} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3,-2) {(a)};
\end{scope}
\begin{scope}[shift={(8,0)}]
\fill[fillc] (2,0) rectangle (3,1) (2,3) rectangle (3,11) (2,15) rectangle (3,16) (3,0) rectangle (4,1) (3,15) rectangle (4,16) (4,0) rectangle (5,16);
\fill[cO] (2,1) rectangle (4,3);
\fill[cI] (3,3) rectangle (4,11);
\fill[cJ] (2,11) rectangle (4,12) (3,12) rectangle (4,15) (2,12) rectangle (3,15);
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (6,16);
\draw[line width=0.7pt] (2,1) rectangle (4,3) (3,3) rectangle (4,7) (3,7) rectangle (4,11) (2,11)--(4,11)--(4,14)--(3,14)--(3,12)--(2,12)--cycle (2,12)--(3,12)--(3,14)--(4,14)--(4,15)--(2,15)--cycle;
\path[font=\tiny\sffamily] (3,2) node {O} (3.5,5) node {I} (3.5,9) node {I} (3.5,12.5) node {J} (2.5,13.5) node {J};
\draw[line width=0.5pt] (0,0) rectangle (6,16);
\foreach \c in {1,...,6} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3,-2) {(b)};
\node[right,font=\tiny] at (6.4,13) {top room};
\node[right,font=\tiny] at (6.4,7) {shaft};
\node[right,font=\tiny,align=left] at (6.4,2) {bottom\\gap};
\draw[line width=0.4pt] (6.15,11.05) -- (6.3,11.05) -- (6.3,14.95) -- (6.15,14.95);
\draw[line width=0.4pt] (6.15,3.05) -- (6.3,3.05) -- (6.3,10.95) -- (6.15,10.95);
\draw[line width=0.4pt] (6.15,1.05) -- (6.3,1.05) -- (6.3,2.95) -- (6.15,2.95);
\end{scope}
\begin{scope}[shift={(22,9)}]
\fill[fillc] (2,0) rectangle (3,6) (3,0) rectangle (4,7) (4,0) rectangle (5,6) (5,6) rectangle (6,7);
\fill[cZ] (0,0) rectangle (1,5) (1,0) rectangle (2,6);
\fill[cL] (0,5) rectangle (1,7) (1,6) rectangle (3,7);
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (6,7);
\begin{scope}
\clip (0,0) rectangle (6,7);
\foreach \k in {-1,1,3} \draw[line width=0.7pt] (0,\k)--(1,\k)--(1,\k+1)--(2,\k+1)--(2,\k+3)--(1,\k+3)--(1,\k+2)--(0,\k+2)--cycle;
\end{scope}
\draw[line width=0.7pt] (0,5)--(1,5)--(1,6)--(3,6)--(3,7)--(0,7)--cycle;
\path[font=\tiny\sffamily] (0.5,1.5) node {Z} (0.5,3.5) node {Z} (1.5,6.5) node {L};
\node[font=\tiny] at (4.5,6.5) {p};
\draw[line width=0.5pt] (0,0) rectangle (6,7);
\foreach \y/\l in {0/H{-}6,4/H{-}2,5/H{-}1,6/H} \node[left,font=\tiny] at (0,\y+0.5) {$\l$};
\foreach \c in {1,...,6} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3,-2) {(c)};
\end{scope}
\begin{scope}[shift={(33,7)}]
\fill[fillc] (2,0) rectangle (3,6) (2,7) rectangle (3,9) (3,0) rectangle (4,7) (4,0) rectangle (5,8) (5,7) rectangle (6,8);
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (6,9);
\draw[line width=0.6pt,dashed] (3,7)--(4,7)--(4,8)--(6,8)--(6,9)--(3,9)--cycle;
\node[font=\tiny] at (2.5,6.5) {n};
\node[font=\tiny] at (4.5,8.5) {$\Lambda$};
\draw[line width=0.5pt] (0,0) rectangle (6,9);
\foreach \y/\l in {0/H{-}8,6/H{-}2,7/H{-}1,8/H} \node[left,font=\tiny] at (0,\y+0.5) {$\l$};
\foreach \c in {1,...,6} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3,-2) {(d)};
\end{scope}
\begin{scope}[shift={(41,7)}]
\fill[fillc] (2,0) rectangle (3,6) (2,7) rectangle (3,9) (3,0) rectangle (4,7) (4,0) rectangle (5,8) (5,7) rectangle (6,8);
\fill[cZ] (0,0) rectangle (1,3) (1,0) rectangle (2,4);
\fill[cT] (0,3) rectangle (1,7) (1,4) rectangle (2,7) (2,6) rectangle (3,7);
\fill[cO] (0,7) rectangle (2,9);
\fill[cL] (3,7) rectangle (4,9) (4,8) rectangle (6,9);
\draw[gray!60,line width=0.1pt,step=1] (0,0) grid (6,9);
\begin{scope}
\clip (0,0) rectangle (6,9);
\foreach \k in {-1,1} \draw[line width=0.7pt] (0,\k)--(1,\k)--(1,\k+1)--(2,\k+1)--(2,\k+3)--(1,\k+3)--(1,\k+2)--(0,\k+2)--cycle;
\end{scope}
\draw[line width=0.7pt] (0,3)--(1,3)--(1,4)--(2,4)--(2,5)--(1,5)--(1,6)--(0,6)--cycle (0,6)--(1,6)--(1,5)--(2,5)--(2,6)--(3,6)--(3,7)--(0,7)--cycle (0,7) rectangle (2,9) (3,7)--(4,7)--(4,8)--(6,8)--(6,9)--(3,9)--cycle;
\path[font=\tiny\sffamily] (0.5,1.5) node {Z} (0.5,4.5) node {T} (1.5,5.5) node {T} (1,8) node {O} (4.5,8.5) node {L};
\draw[line width=0.5pt] (0,0) rectangle (6,9);
\foreach \c in {1,...,6} \node[below,font=\tiny] at (\c-0.5,0) {\c};
\node[font=\scriptsize] at (3,-2) {(e)};
\end{scope}
\end{tikzpicture}
\caption{The $6$-column constructions; filled cells are grey. (a) One bucket with $a=2$ ($g=b+10$) and the rows around it; columns $1$--$2$ are the corridor, and column~$6$ holds the holes (Section~\ref{sec:six}) or the alley (Section~\ref{sec:sixclear}). (b) Its intended fill: the opener $\pO$, the fillers $\pI_0,\pI_1$ and the closers $\pJ_1,\pJ_2$. (c) The top rows of $G_6(P)$ after the intended play: $\pZ_{m-1}$, $\pZ_m$ and the final $\pL$ in the notch $(3,H)$; the pit $p=(5,H)$ and the holes stay unfilled, and no row ever clears. (d) The top rows of $G_6'(P)$, with the notch $n=(3,H-2)$, the lock $\Lambda$ (dashed), the lid $(6,H-1)$ and the top of the alley. (e) Their intended fill: $\pZ_m$, $\pT_a$, $\pT_b$, $\pO_{\mathrm{top}}$, and the key $\pL$ on $\Lambda$, which completes rows $H-1$ and $H$.}\label{fig:six}
\end{figure}

\subsection{Completeness}\label{sec:sixcomp}

\begin{proof}[Proof of Proposition~\ref{prop:sixcomp}]
Let $S_1,\dots,S_s$ be triples with sum $T$. In window $j$ the three pieces $\pO$ go to the bottom gaps of the buckets of $S_j$, the $T$ pieces $\pI$ to their shafts ($a_i$ to bucket $i$, from the bottom up), and the six $\pJ$'s to their top rooms, $\pJ_1$ before $\pJ_2$ in each. Phase~2 places $\pZ_1,\dots,\pZ_m$ and the $\pL$. During phase~1 the corridor is empty. Each piece starts above the board in the orientation named below and moves by $\mathsf L$, $\mathsf R$ and $\mathsf D$ only:
\begin{itemize}[leftmargin=*,nosep]
\item the $\pO$ descends the corridor in columns $1$--$2$ and, at rows $b,b+1$, moves $\mathsf R$ twice through the bottom gap; it rests on the filled cells $(3,b-1)$, $(4,b-1)$;
\item an $\pI$ descends vertically in column~$2$, at rows $g,\dots,g+3$ moves $\mathsf R$ twice through the top gap, and drops down column~$4$ onto the $\pO$ or the previous $\pI$;
\item $\pJ_1$, with its three-cell column on the right and its fourth cell at the bottom left, descends with that column in column~$2$, and with its fourth cell at row $g$ moves $\mathsf R$ twice;
\item $\pJ_2$, with its three-cell column on the left and its fourth cell at the top right, descends with that column in column~$1$, and with that column at rows $g+1,\dots,g+3$ moves $\mathsf R$ twice; its path uses $(3,g+1),\dots,(3,g+3)$ and $(4,g+3)$, which are unfilled after $\pJ_1$, and it rests on $\pJ_1$;
\item each $\pZ_k$ descends vertically in columns $1$--$2$ and rests on the floor and the filled cell $(2,1)$, or on $\pZ_{k-1}$;
\item the $\pL$ starts wholly above the board, flat with its fourth cell at $(1,H+1)$ under the left end of its three-cell row, and drops two rows, filling the notch.
\end{itemize}
Every move above meets only cells of the corridor, which is empty in phase~1 and filled from the bottom up in phase~2; cells of the piece's own bucket, which only the earlier pieces of that bucket have filled, in the order $\pO$, the $\pI$'s, $\pJ_1$, $\pJ_2$; and filled cells at fixed offsets from $b$, $g$ or $H$. So the moves are legal in every instance and in every rotation model, as in Section~\ref{sec:colcomp}, and each piece ends in a state from which $\mathsf D$ is not legal, which is a lock placement. No piece locks with a cell above row $H$, and no row clears, since every row keeps its hole or the pit.
\end{proof}

\subsection{Soundness}\label{sec:sixsound}

In this subsection the rotation model is \Rd{ROT-INST} or \Rd{ROT-BOX}, and we fix a play of $G_6(P)$ that places every piece. Let $F$ be the union of $K$ and the cells of the buckets: the unfilled cells other than the pit and the holes.

\begin{lemma}[no clears]\label{lem:sixA}
No row clears during the play, and the pieces tile $F$ exactly.
\end{lemma}

\begin{proof}
By induction over the locks. While no row has cleared, the holes are unfilled cells that are not joined to the region above the board, so by Lemma~\ref{lem:admissible} no piece covers them, and by Lemma~\ref{lem:pit} no piece covers the pit. So every row $1,\dots,H-1$ keeps its hole and row $H$ its pit, no row is full, and nothing clears. The pieces lie in the board (\Rd{LOSS-PLO}), are disjoint, lie in $F$, and have total area $|F|$ (Section~\ref{sec:sixcons}).
\end{proof}

\begin{lemma}[fillers]\label{lem:sixB}
Every $\pI$ lies in column~$4$ of some bucket, and bucket $i$ contains exactly $a_i$ of them.
\end{lemma}

\begin{proof}
Fix a bucket, with $b$, $g$, $a$, and call the cells $(4,y)$ with $b+3\le y\le g-3$ its \emph{$\pI$-only cells}; there are $4a-3$ of them. A horizontal $\pI$ on one of them would need $(3,y)$ or $(5,y)$, which are filled. A state of another piece that meets $(4,y)$ has a cell in column $3$ or $5$ within two rows of $y$, as the piece is at least two columns wide and at most three rows high. For $y\ge b+4$ all these cells are filled. For $y=b+3$ the only unfilled one is $(3,b+1)$, and the state is the $\pJ$ on $(3,b+1),(4,b+1),(4,b+2),(4,b+3)$. By Lemma~\ref{lem:mono} and the definitions of the turns, every state from which a move under \Rd{ROT-INST} or \Rd{ROT-BOX} leads to this $\pJ$ covers one of $(3,b+2)$, $(3,b+3)$ or a cell of column~$5$: the $\pJ$ one row higher, one column to the left or one column to the right does, and so do the two orientations of the $\pJ$ that turn into it, about its centre $(4,b+2)$ under \Rd{ROT-INST} and in its box on columns $3$--$5$ and rows $b+1,\dots,b+3$ under \Rd{ROT-BOX}. These cells stay filled (Lemma~\ref{lem:sixA}), and start states lie above the board, so this $\pJ$ is never reached, and no reachable state of a piece other than $\pI$ meets the $\pI$-only cells. An enumeration confirms this (Appendix~\ref{app:checks}). By Lemma~\ref{lem:sixA} the $\pI$-only cells are covered, so by vertical $\pI$'s in column~$4$, each covering at most four of them; so at least $a_i$ pieces $\pI$ lie in column~$4$ of bucket $i$. The sequence has $\sum_ia_i$ pieces $\pI$, so each of them lies in column~$4$ of a bucket, $a_i$ of them in bucket $i$.
\end{proof}

\begin{lemma}[corridor bottom]\label{lem:sixC}
The cell $(1,1)$ is covered by the $\pZ$ on $(1,1),(1,2),(2,2),(2,3)$.
\end{lemma}

\begin{proof}
Columns $3$--$5$ are filled in rows $1$--$5$, so the piece covering $(1,1)$ lies in the corridor. The cell $(1,1)$ has the single unfilled neighbour $(1,2)$, and the piece is the $\pZ$ of the lemma, the $\pI$ on $(1,1),\dots,(1,4)$, the $\pJ$ on $(1,1),(1,2),(1,3),(2,3)$, or the $\pT$ on $(1,1),(1,2),(1,3),(2,2)$. There is no $\pT$ in the sequence, and the $\pI$ is excluded by Lemma~\ref{lem:sixB}. The piece of the tiling of Lemma~\ref{lem:sixA} that covers $(2,2)$ contains an unfilled neighbour of $(2,2)$, which is $(1,2)$ or $(2,3)$, as $(2,1)$ and $(3,2)$ are filled; both are cells of that $\pJ$, which does not contain $(2,2)$. So the $\pJ$ is excluded too.
\end{proof}

\begin{lemma}[corridor lemma]\label{lem:sixD}
No piece of phase~1 has a cell in $K$.
\end{lemma}

\begin{proof}
Suppose one has, and let $P$ be the first piece of phase~1 with a cell in $K$. By Lemma~\ref{lem:sixB}, $P$ is an $\pO$ or a $\pJ$. When $P$ locks, $K$ is otherwise empty and every earlier piece lies in a bucket.

(a) If $P$ covers $(1,1)$ or $(2,2)$, it contradicts Lemma~\ref{lem:sixC}, as the $\pZ$ of that lemma covers both and $P$ is not a $\pZ$.

(b) Otherwise $P$ misses $(1,1)$ and $(2,2)$, and $(1,1)$ is unfilled after $P$. We first find a row $y$ with $(2,y),(3,y)\in P$. Inside $K$, the only filled cells directly below cells of the corridor are the floor under $(1,1)$ and the cell $(2,1)$ under $(2,2)$; as $K$ is otherwise empty and $P$ misses these two cells, a piece lying in columns $1$--$2$ could move down, so $P$ has a cell in a column $\ge3$. If $P$ also has a cell in columns $1$--$2$, then, as $P$ is connected, it has two adjacent cells $(2,y),(3,y)$. Otherwise $P$ meets $K$ only at the notch $(3,H)$, whose neighbours are $(2,H)$, the filled cells $(4,H)$ and $(3,H-1)$, and the cell above the board; $P$ has another cell next to the notch and none above the board (\Rd{LOSS-PLO}), so it contains $(2,H)$, against the case. Since $(3,y)$ is unfilled before $P$, row $y$ is a row of the bottom or the top gap of a bucket, or $y=H$; in particular $y\ge b_1=6$. After $P$ every unfilled cell of row $y$ is pinched: $(1,y)$ lies between the wall and $(2,y)$; $(4,y)$, if unfilled, between $(3,y)$ and $(5,y)$, as column~$5$ is filled in rows $1,\dots,H-1$ and $(4,H)$ is filled; and the hole $(6,y)$ and the pit $(5,H)$ are pinched on every board.

Let $R$ be the set of cells $c$, unfilled after $P$, that are joined to $(1,1)$ by a path $(1,1)=c_0,c_1,\dots,c_k=c$ of unfilled, adjacent cells with $c_1,\dots,c_k$ not pinched. Every unfilled neighbour of a cell of $R$ lies in $R$ or is pinched. A path from row~$1$ to row $y$ meets row $y$ at some $c_j$ with $j\ge1$, which would be pinched; so $R$ lies in rows $1,\dots,y-1$ and has no cell in row $H$. $R$ contains the pinched cell $(1,1)$, which Lemma~\ref{lem:pinched} allows. Later locks only fill cells (Lemma~\ref{lem:sixA}), and an unfilled pinched cell stays pinched, so on every later board the unfilled cells of $R$ form a set as in Lemma~\ref{lem:pinched} for that board. The $\pZ$ of Lemma~\ref{lem:sixC}, a piece of phase~2, covers $(1,1)\in R$, and its lock state is reachable, against Lemma~\ref{lem:pinched}.
\end{proof}

By Lemmas~\ref{lem:sixA} and~\ref{lem:sixD}, the pieces of phase~1 lie in the buckets and have the total area of the buckets, and distinct buckets are not adjacent. Hence \emph{every bucket is tiled exactly by pieces of phase~1}, whose letters are $\pO$, $\pI$ and $\pJ$. Fix a bucket with $b$, $g$, $a$.

\begin{lemma}[bucket tiling]\label{lem:sixE}
The bucket holds exactly its intended pieces: the opener $\pO$, the fillers $\pI_0,\dots,\pI_{a-1}$, $\pJ_1$ and $\pJ_2$.
\end{lemma}

\begin{proof}
The cell $(3,b)$ has the unfilled neighbours $(2,b)$, a corridor cell excluded by Lemma~\ref{lem:sixD}, $(3,b+1)$ and $(4,b)$. An $\pO$, $\pI$ or $\pJ$ inside the bucket that contains $(3,b)$ is the opener: the $\pJ$ on $(3,b),(4,b),(4,b+1),(4,b+2)$ would leave $(3,b+1)$ without an unfilled neighbour in the bucket, and no $\pI$ fits. So the bucket contains the opener; there are $3s$ pieces $\pO$ in phase~1, so it contains no other $\pO$. Next, $(4,b+2)$ has the neighbours $(4,b+1)$, a cell of the opener, and $(4,b+3)$ in the bucket, and a piece through it other than a vertical $\pI$ would need a cell of column $3$ or $5$ within two rows, and these are filled or belong to the opener; so $\pI_0$ lies on $(4,b+2),\dots,(4,b+5)$. Inductively, if $\pI_0,\dots,\pI_{k-1}$ cover $(4,b+2),\dots,(4,b+1+4k)$ and $k<a$, the cell $(4,b+2+4k)$ is an $\pI$-only cell (as $b+2+4k\le b+4a-2\le g-3$), so it is the bottom cell of the next $\pI$. This places $a$ pieces $\pI$ on $(4,b+2),\dots,(4,g-1)$, which by Lemma~\ref{lem:sixB} are all the $\pI$'s of the bucket. The top room remains, and as the bucket has no further $\pO$ or $\pI$, it is tiled by pieces $\pJ$, which inside two columns are vertical. The $\pJ$ covering $(3,g)$ is $\pJ_1$ or the $\pJ$ on $(3,g),(3,g+1),(3,g+2),(4,g+2)$; the latter leaves $(4,g),(4,g+1),(3,g+3),(4,g+3)$, which do not form a piece. So the top room holds $\pJ_1$, and its other four cells form $\pJ_2$. Enumerations of the tilings of the bucket by $\pO$, $\pI$, $\pJ$ confirm this (Appendix~\ref{app:checks}).
\end{proof}

\begin{lemma}[order]\label{lem:sixF}
In each bucket the opener precedes every $\pI$, the $\pI$'s precede $\pJ_1$, and $\pJ_1$ precedes $\pJ_2$.
\end{lemma}

\begin{proof}
An $\pI$ on $(4,y),\dots,(4,y+3)$ locks only if $(4,y-1)$ is filled (\Rd{LOCK-DROP}), so $\pI_0$ follows the opener and each $\pI_k$ follows $\pI_{k-1}$. A vertical $\pI$ enters column~$4$ of the bucket only by a move $\mathsf R$ from column~$3$, which needs four unfilled cells of column~$3$ in consecutive rows: only the top gap $(3,g),\dots,(3,g+3)$, with $(4,g),\dots,(4,g+3)$ unfilled. Indeed column~$5$ and the cell above the top room are filled, and the bottom gap is two rows high; a turn under \Rd{ROT-INST} or \Rd{ROT-BOX} of a horizontal $\pI$ inside the board, which fits only in rows with columns $1$--$4$ unfilled, gives a vertical $\pI$ in column $2$ or $3$; above the board an $\pI$ can turn vertical in column $4$ or $5$, but $(4,H)$ and $(5,H-1)$ are filled, so it cannot descend into either column there. $\pJ_1$ covers $(3,g)$ and $(4,g),(4,g+1),(4,g+2)$, so every $\pI$ of the bucket precedes $\pJ_1$. The cells below $\pJ_2$ that are not in it are $(3,g)$ and $(4,g+2)$, both in $\pJ_1$, so $\pJ_2$ locks only after $\pJ_1$.
\end{proof}

\begin{lemma}[windows]\label{lem:sixG}
Let $A_j$ be the set of buckets whose opener is placed by the end of window $j$. Then $|A_j|=3j$ and $\sum_{i\in A_j}a_i=jT$. Hence the buckets that receive their opener in window $j$ form a triple with sum $T$, and these triples form a solution of $P$.
\end{lemma}

\begin{proof}
Window $j$ ends after $3j$ pieces $\pO$, $jT$ pieces $\pI$ and $6j$ pieces $\pJ$. Each $\pO$ of phase~1 is the opener of a different bucket (Lemma~\ref{lem:sixE}), so $|A_j|=3j$. Every placed $\pI$ lies in a bucket whose opener is placed (Lemma~\ref{lem:sixF}), so the $jT$ pieces $\pI$ lie in the shafts of $A_j$ and $\sum_{i\in A_j}a_i\ge jT$. A top room holds two $\pJ$'s, so at least $3j$ buckets have $\pJ_1$ placed; each of them has its opener and all its $\pI$'s placed (Lemma~\ref{lem:sixF}), so it lies in $A_j$ with a full shaft. So all $3j$ buckets of $A_j$ are full, and $\sum_{i\in A_j}a_i=jT$. Every bucket receives its opener in some window.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:six}}\label{sec:sixproof}

\begin{proof}[Proof of Proposition~\ref{prop:sixsound}]
A yes-instance of \Surv{} has a play that places every piece, and Lemma~\ref{lem:sixG} turns it into a solution of $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
Let $c=6$. The map $P\mapsto G_6(P)$ is computable in polynomial time for $P$ in unary, and its boards have no full and no empty row. Proposition~\ref{prop:sixcomp} maps yes-instances to yes-instances of \Surv, under every rotation model, and under \Rd{ROT-INST} and \Rd{ROT-BOX} Proposition~\ref{prop:sixsound} maps no-instances to no-instances. Membership in $\NP$ is Proposition~\ref{prop:np}, by Lemma~\ref{lem:models}. For $c>6$, fill the columns $7,\dots,c$ in rows $1,\dots,H$: the region above the board is wider, but the unfilled cells of the board, and so the states inside it, do not change, the holes keep filled horizontal neighbours, and every argument above is about cells of the board or reachability from above the board, which is unchanged.
\end{proof}

\subsection{What changes from seven columns}\label{sec:sixdiff}

The board of Section~\ref{sec:cols} is a corridor (two columns), a wall with gaps, a bucket (two), a wall and an alley, seven columns in all. Here the bucket is one cell wide and its fillers are vertical $\pI$'s, which saves one column. A shaft one cell wide cannot take an opener other than an $\pI$ from above, so the opener enters from the side, through the bottom gap; an $\pI$ placed before it would drop to $(4,b),\dots,(4,b+3)$, after which $(3,b)$ and $(3,b+1)$ could be covered only together with corridor cells. The $\pI$'s enter through the top gap, four rows high, which then becomes the room of the closers. Row clears are excluded outright rather than delayed: every row below the top has a sealed hole, under a lid held in place by the pit of the top row (Lemma~\ref{lem:pit}); this is why Theorem~\ref{thm:six} is about survival only. Lemma~\ref{lem:sixB} is a counting argument on the $\pI$-only cells, which replaces the need, in Section~\ref{sec:cols}, to keep the $\pI$'s out of the corridor until the alley opens. Lemmas~\ref{lem:sixC} and~\ref{lem:sixD} follow Lemmas~\ref{lem:corrbottom} and~\ref{lem:corridor}, and Lemma~\ref{lem:pinched} extends Lemma~\ref{lem:zchoke} to several pinched cells. The corridor lemma needs no enumeration here: after the first piece of phase~1 in $K$, some row has all its unfilled cells pinched, and that row separates $(1,1)$ from the region above the board in the sense of Lemma~\ref{lem:pinched}.

\paragraph{Scope.} Proposition~\ref{prop:sixcomp} holds under every rotation model. Proposition~\ref{prop:sixsound} is not claimed for \Rd{ROT-SRS}: Lemmas~\ref{lem:mono}, \ref{lem:pinched} and the reachability argument of Lemma~\ref{lem:sixB} use that turns have no kicks, and with kicks filling a cell can make a move possible \cite{pei26b}, and a $\pZ$ can be kicked through a one-cell gap (Remark~\ref{rem:nonmembers}). Nor is it claimed for the class \Rd{ROT-REAS}: the soundness proof uses the turns of \Rd{ROT-INST} and \Rd{ROT-BOX} in Lemmas~\ref{lem:pinched}, \ref{lem:sixB} and~\ref{lem:sixF}, and the conditions of Definition~\ref{def:reas} say nothing about the pinched cells of Lemma~\ref{lem:sixD}, which need not be cut cells, since the shaft of the bucket at the level of $P$ is a second route. On $G_6(P)$ no row can ever clear, so the board never empties; Section~\ref{sec:sixclear} treats clearing.

\section{Six columns: clearing}\label{sec:sixclear}

This section proves Theorem~\ref{thm:sixclear}. The board agrees with that of Section~\ref{sec:six} below its top rows; there the notch moves down, a lock fills the two top rows, and the holes become an alley that the lock keeps closed until the last phase.

\begin{proposition}[completeness]\label{prop:sclcomp}
If $P$ is a yes-instance of 3-Partition, the play of Section~\ref{sec:sclcomp} empties the board of $G_6'(P)$ under \Rd{ROT-INST}. Every piece moves by $\mathsf L$, $\mathsf R$ and $\mathsf D$ only, except the piece $\pT_b$ of phase~2, which turns once.
\end{proposition}

\begin{proposition}[soundness]\label{prop:sclsound}
Under \Rd{ROT-INST} and under \Rd{ROT-BOX}: if some play of $G_6'(P)$ empties the board after some piece, as in a yes-instance of \Clear, \ClearAny{} or \ClearPre, then $P$ is a yes-instance of 3-Partition.
\end{proposition}

\subsection{The construction}\label{sec:sclcons}

The rows $b_i$, $g_i$, the buckets (bottom gap, column~$4$, top gap), the corridor ($(1,y)$ for $1\le y\le H$ and $(2,y)$ for $2\le y\le H$) and every cell in rows $\le H-3$ are as in Section~\ref{sec:sixcons}, with these changes (Figure~\ref{fig:six}(d)):
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item $H$ is the least number with $H\ge g_{3s}+10$ and $H\equiv2\pmod 4$, and $m=(H-6)/2$;
\item the \emph{notch} is $(3,H-2)$, which is unfilled; $(3,H-1)$, $(3,H)$, $(4,H-2)$ and $(5,H-2)$ are filled; $K$ is the union of the corridor and the notch;
\item the \emph{lock} is $\Lambda=\{(4,H-1),(4,H),(5,H),(6,H)\}$, the cells of an $\pL$ with its three-cell row in row $H$ and its fourth cell under the left end; $(5,H-1)$ is filled;
\item the \emph{alley} $(6,y)$, $1\le y\le H-2$, is unfilled, and the \emph{lid} $(6,H-1)$ is filled; column~$5$ is filled in rows $1,\dots,H-1$. There is no pit and there are no holes.
\end{itemize}
The cells next to $\Lambda$ inside the board, $(3,H)$, $(3,H-1)$, $(4,H-2)$, $(5,H-1)$ and $(6,H-1)$, are filled. Every row has a filled cell ($(3,H)$, $(3,H-1)$, or a cell of column~$5$) and an unfilled one (in column~$1$), so the board has no full and no empty row. The intended pieces are those of phase~1 of Section~\ref{sec:sixcons}; then $\pZ_k$ on $(1,2k-1),(1,2k),(2,2k),(2,2k+1)$ for $k=1,\dots,m$; $\pT_a$ on $(1,H-5),(1,H-4),(1,H-3),(2,H-4)$; $\pT_b$ on $(1,H-2),(2,H-3),(2,H-2),(3,H-2)$; $\pO_{\mathrm{top}}$ on $(1,H-1),(2,H-1),(1,H),(2,H)$; the \emph{key}, an $\pL$ on $\Lambda$; and $(H-2)/4$ vertical $\pI$'s in the alley. The instance $G_6'(P)$ consists of this board and the sequence
\[
\text{1: } (\pO^3\,\pI^T\,\pJ^6)^s,\qquad \text{2: } \pZ^m\,\pT\,\pT\,\pO,\qquad \text{the key: } \pL,\qquad \text{3: } \pI^{(H-2)/4}.
\]
Phase~1 has the area of the buckets, as in Section~\ref{sec:sixcons}; phase~2 has $4m+12=2H$ cells, as many as the $2H-1$ cells of the corridor and the notch together; the key has the four cells of $\Lambda$; and phase~3 has the $H-2$ cells of the alley.

\subsection{Completeness}\label{sec:sclcomp}

\begin{proof}[Proof of Proposition~\ref{prop:sclcomp}]
Phase~1 is played as in Section~\ref{sec:sixcomp}, with $\mathsf L$, $\mathsf R$, $\mathsf D$ only. Each $\pZ_k$ descends vertically in columns $1$--$2$. $\pT_a$ descends pointing right (its three-cell bar in column~$1$, its fourth cell in column~$2$) and rests on $\pZ_m$. $\pT_b$ descends pointing left, with its bar on $(2,H-3),(2,H-2),(2,H-1)$ and its fourth cell at $(1,H-2)$, and at that height turns into the state pointing down with its bar on $(1,H-2),(2,H-2),(3,H-2)$ and its fourth cell at $(2,H-3)$; under \Rd{ROT-INST} this is a counterclockwise turn about the middle of the bar, $(2,H-2)$, and needs only the notch $(3,H-2)$ to be unfilled. $\pO_{\mathrm{top}}$ drops onto $\pT_b$. The key starts wholly above the board, with its three-cell row in row $H+2$ and its fourth cell at $(4,H+1)$, and drops two rows onto $\Lambda$. Rows $H-1$ and $H$ are then full and clear, the alley $(6,1),\dots,(6,H-2)$ is open to the empty rows above it, and each $\pI$ of phase~3, dropped vertically into the alley, covers $(6,1),\dots,(6,4)$ and clears rows $1$--$4$, as every other cell of these rows is filled. After the last $\pI$ the board is empty. The moves meet only cells whose state, relative to $b$, $g$ or $H$, is the same in every instance, as in Section~\ref{sec:sixcomp}; and no piece locks with a cell above row $H$.
\end{proof}

\subsection{Soundness}\label{sec:sclsound}

\begin{lemma}[enclosed lock]\label{lem:lockK}
Let $B$ be a board and $\Lambda$ a set of four unfilled cells of $B$ that form a placement of a tetromino, such that every unfilled neighbour inside the board of a cell of $\Lambda$ lies in $\Lambda$. Then a piece that locks on $B$ without losing and meets $\Lambda$ covers exactly $\Lambda$.
\end{lemma}

\begin{proof}
The piece is connected and its cells are unfilled. From a cell of $\Lambda$, every step to a neighbour stays in $\Lambda$ or leaves the board; a cell beside the side walls or the floor is filled, and a cell above the board makes the lock lose (\Rd{LOSS-PLO}). So all four cells lie in $\Lambda$.
\end{proof}

In the rest of this subsection the rotation model is \Rd{ROT-INST} or \Rd{ROT-BOX}, and we fix a play of $G_6'(P)$ that empties the board after piece $t\ge1$. Let $F$ be the union of $K$ and the cells of the buckets.

\begin{lemma}[nothing clears before the key]\label{lem:sclA}
\begin{enumerate}[label=(\roman*),nosep]
\item No row clears before the key locks.
\item $t=n$, and every $\pI$ lies in column~$4$ of a bucket or in the alley: bucket $i$ contains $a_i$ pieces $\pI$, all of phase~1, and the alley contains the $(H-2)/4$ pieces $\pI$ of phase~3.
\item The pieces before the key tile $F$ exactly, and the key covers $\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) While no row has cleared, the five cells next to $\Lambda$ are filled, so by Lemma~\ref{lem:lockK} a piece that locks and meets $\Lambda$ is an $\pL$ on $\Lambda$, and the sequence has one $\pL$, the key. So before the key, rows $H-1$ and $H$ keep the unfilled cells $(4,H-1)$ and $(6,H)$. While row $H-1$ stands, the lid and column~$5$ enclose the alley, which by Lemma~\ref{lem:admissible} no piece enters, so every row $1,\dots,H-2$ keeps an unfilled alley cell. By induction over the locks, no row is full before the key.

(ii) Every row has a filled cell of the initial board, and filled cells disappear only when their row clears, so every row of the initial board clears by piece $t$, and each of its unfilled cells is covered before its row clears. Each cell of a piece covers at most one of them, and the initial board has $4n$ unfilled cells (Section~\ref{sec:sclcons}), so $4t\ge4n$ and $t=n$. The $H-2$ alley cells are covered only after the key, since by~(i) the alley is enclosed until then; the pieces after the key are exactly the $(H-2)/4$ pieces $\pI$ of phase~3, and each covers at most four alley cells, so each lies wholly in the alley. Hence every piece that meets a shaft comes before the key, when nothing has cleared, and the argument of Lemma~\ref{lem:sixB} applies: the $\pI$-only cells of bucket $i$ are covered by vertical $\pI$'s in column~$4$, at least $a_i$ of them. These are pieces of phase~1, which has $\sum_ia_i$ pieces $\pI$, so every $\pI$ of phase~1 lies in column~$4$ of a bucket, $a_i$ of them in bucket $i$.

(iii) Row $H$ must clear, and by~(i) and~(ii) its cell $(6,H)$ can be covered only by the key, which then lies on $\Lambda$ by Lemma~\ref{lem:lockK}. A cell of $F$ is covered before its row clears; rows clear only from the key on, by~(i), and the pieces after the key lie in the alley, by~(ii); so the pieces before the key cover $F$. They avoid $\Lambda$ and the alley, by~(i), are disjoint, as nothing has cleared, and have total area $|F|$.
\end{proof}

From here on, the pieces before the key behave as the whole play of Section~\ref{sec:sixsound}: nothing clears, and they tile $F$ exactly.

\begin{lemma}[corridor bottom]\label{lem:sclC}
The cell $(1,1)$ is covered by the $\pZ$ on $(1,1),(1,2),(2,2),(2,3)$ or by the $\pT$ on $(1,1),(1,2),(1,3),(2,2)$. In both cases the piece also covers $(2,2)$ and belongs to phase~2.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:sixC}, the piece covering $(1,1)$ is one of these two, the $\pI$ on $(1,1),\dots,(1,4)$, or the $\pJ$ on $(1,1),(1,2),(1,3),(2,3)$. The $\pI$ is excluded by Lemma~\ref{lem:sclA}(ii), and the $\pJ$ by the tiling of Lemma~\ref{lem:sclA}(iii), as in Lemma~\ref{lem:sixC}. The letters $\pZ$ and $\pT$ occur only in phase~2.
\end{proof}

\begin{lemma}[corridor lemma]\label{lem:sclD}
No piece of phase~1 has a cell in $K$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:sixD} applies, with three changes. (1) In~(a), the piece of Lemma~\ref{lem:sclC} covers $(1,1)$ and $(2,2)$, and $P$, an $\pO$ or a $\pJ$ by Lemma~\ref{lem:sclA}(ii), is not that piece. (2) In~(b), the notch $(3,H-2)$ has the single unfilled neighbour $(2,H-2)$, as $(4,H-2)$, $(3,H-3)$ and $(3,H-1)$ are filled, so a piece $P$ that meets $K$ only at the notch contains $(2,H-2)$. Hence again some row $y$ has $(2,y),(3,y)\in P$, and $y$ is a row of a gap of a bucket or $y=H-2$, so $6\le y\le H-2$. After $P$ every unfilled cell of row $y$ is pinched: $(1,y)$ by the wall and $(2,y)$; $(4,y)$, if unfilled, by $(3,y)$ and $(5,y)$, as $y\le H-1$; and the alley cell $(6,y)$ by $(5,y)$ and the wall. So the set $R$ lies in rows $1,\dots,y-1$. (3) The piece of Lemma~\ref{lem:sclC} that covers $(1,1)$ is a $\pZ$ or a $\pT$ placed before the key, so on its board nothing has cleared (Lemma~\ref{lem:sclA}(i)), and the unfilled cells of $R$ form a set as in Lemma~\ref{lem:pinched}, which holds for the $\pZ$ and for the $\pT$. This is a contradiction.
\end{proof}

Lemmas~\ref{lem:sixE}--\ref{lem:sixG} now hold for $G_6'(P)$, with Lemma~\ref{lem:sclA} in place of Lemmas~\ref{lem:sixA} and~\ref{lem:sixB}, and Lemmas~\ref{lem:sclC} and~\ref{lem:sclD} in place of Lemmas~\ref{lem:sixC} and~\ref{lem:sixD}: their proofs use only these lemmas, the letters $\pO$, $\pI$, $\pJ$ of phase~1 and their numbers. (By Lemmas~\ref{lem:sclA}(iii) and~\ref{lem:sclD} the pieces of phase~1 tile the buckets, so $\pO_{\mathrm{top}}$ lies in $K$.) One sentence of the proof of Lemma~\ref{lem:sixF} changes: above the board an $\pI$ can turn vertical in column $4$ or $5$, but in column~$4$ it meets $\Lambda$, which only the key may cover (Lemma~\ref{lem:lockK}), and it cannot pass the filled $(4,H-2)$; in column~$5$ the cell $(5,H-1)$ is filled. So it cannot descend to a bucket.

\subsection{Proofs of Theorem~\ref{thm:sixclear} and Corollary~\ref{cor:thresholds}}\label{sec:sclproof}

\begin{proof}[Proof of Proposition~\ref{prop:sclsound}]
By Lemma~\ref{lem:sixG} for $G_6'(P)$, the buckets that receive their opener in each window form a solution of $P$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sixclear}]
Let $c=6$. The map $P\mapsto G_6'(P)$ is computable in polynomial time for $P$ in unary, and its boards have no full and no empty row. Under \Rd{ROT-INST}, Proposition~\ref{prop:sclcomp} maps yes-instances to instances on which some play clears the board with the last piece, so to yes-instances of \Clear, \ClearAny{} and \ClearPre, and Proposition~\ref{prop:sclsound} maps no-instances to no-instances of all three. Membership in $\NP$ is Proposition~\ref{prop:np}. For $c>6$, fill the columns $7,\dots,c$ in rows $1,\dots,H$: the cell $(6,H)$ of $\Lambda$ and the alley keep a filled right neighbour, the rows cleared by the key and by the $\pI$'s take the added cells with them, and the area count is unchanged.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:thresholds}, columns]
Theorem~\ref{thm:six} gives $\cS\le6$ for \Rd{ROT-INST} and \Rd{ROT-BOX}, Theorem~\ref{thm:sixclear} gives $\cC\le6$ for \Rd{ROT-INST}, and Theorem~\ref{thm:cols} gives $\cC\le7$ for \Rd{ROT-BOX}. ACD's $2$-column algorithm \cite[Thm.~3.2]{acd20} applies to both models on boards without an empty row below a filled cell (Section~\ref{sec:problems}), which gives the lower bounds.
\end{proof}

\subsection{What changes from survival}\label{sec:scldiff}

The holes of Section~\ref{sec:six} keep every row from clearing; for clearing they become an alley, closed until the end by a lock, as in ACD's $8$-column board \cite[\S4.1.2]{acd20}. The lock must hold in every play, not only in the intended one, so its cells are enclosed (Lemma~\ref{lem:lockK}), and every row from the lid up holds one of them. A lock that is not enclosed can fail: with a $\pT$-shaped lock on $(4,H),(5,H),(6,H),(5,H-1)$ and the notch $(3,H)$ unfilled beside it, the $\pJ$ on $(3,H),(4,H),(5,H),(5,H-1)$ covers the lock's lower cell; once the corridor top is filled, row $H-1$ clears, the unfilled cell $(6,H)$ comes down onto the top of the alley, and the alley opens before any key. With the lock in the two top rows, the alley has $H-2$ cells, so $H\equiv2\pmod4$; the corridor then has $2H-1$ cells, and the notch makes its area a multiple of four. Enclosing $\Lambda$ needs $(3,H-1)$ and $(3,H)$ filled, so the notch lies below the lock rows, and the play fills it with $\pT_b$, which turns at the notch's height. The corridor ending uses two $\pT$'s, so the key is an $\pL$: its letter must occur once in the sequence, which Lemma~\ref{lem:sclA}(i) uses. The soundness proof adds the count $t=n$ of Lemma~\ref{lem:sclA}(ii), which sends the $\pI$'s of phase~3 to the alley, and uses Lemma~\ref{lem:pinched} for the $\pT$ as well as the $\pZ$, as a $\pT$ may cover $(1,1)$.

\paragraph{Scope.} Proposition~\ref{prop:sclsound} holds under \Rd{ROT-BOX}, but Proposition~\ref{prop:sclcomp} does not: under \Rd{ROT-BOX} the target of $\pT_b$ is not reachable, so the intended play fails there (Appendix~\ref{app:checks}). So Theorem~\ref{thm:sixclear} does not cover \Rd{ROT-BOX}, for which seven columns (Theorem~\ref{thm:cols}) remain our bound for clearing. Under \Rd{ROT-SRS} the intended play also empties the board (Appendix~\ref{app:checks}), but soundness is not proved, for the reasons of Section~\ref{sec:sixdiff}; nor is the class \Rd{ROT-REAS} covered.

\section{Discussion}\label{sec:discussion}

\paragraph{Why the notches cannot simply be dropped.} ACD's buckets, like those of Breukelaar et al., have a line of notches, and each number is an initiator, filler and terminator group that switches a bucket between a ``prepped'' and an ``unprepped'' state \cite[\S\S4.1.2, 4.3]{acd20}. In a channel of cross-section two without notches, let $d$ be the difference between the frontiers of its two rows. A non-$\pI$ piece changes $d$ as follows: $\pO$: $0\to0$; $\pJ$: $0\leftrightarrow2$; $\pL$: $0\leftrightarrow-2$; $\pT$: $1\leftrightarrow-1$; $\pS$: $-1\to-1$; $\pZ$: $1\to1$. Every piece undoes itself, so none is accepted in one state and rejected in the other, and that scheme cannot run. The windows avoid the need for such a piece: a bucket's geometry fixes the order of its pieces ($\pJ$ first, $\pL$ last), and the sequence does the rest. This saves one row and one column; the lock's open $\pI$-slot and the alley open at the top replace ACD's $\pT$-lock and $\pO$-lock, because no $\pI$ arrives before the end. On six columns the $\pI$'s are the fillers and arrive in every window, so they are counted instead (Lemma~\ref{lem:sixB}), and rows are kept from clearing by sealed holes under a pit (Section~\ref{sec:six}) or by an enclosed lock (Section~\ref{sec:sixclear}).

\paragraph{What the soundness proofs use.} The $3$-row soundness uses only that a lock placement lies inside the board on unfilled cells joined to the region above the board, and that rows clear only when full; it uses neither the squeeze restriction nor any property of kicks. No step assumes that only an $\pI$ can enter a region behind a one-cell choke, which would be false: in every rotation model a $\pJ$ or $\pL$ can push one cell past such a choke by translations. The sealed lock holes admit nothing, and the top hole and the alley admit only an $\pI$ because they are one cell high or wide. The corridor lemma lets any piece enter the region below $P$ and uses the $\pZ$-choke condition only for the $\pZ$, which is why we verify that condition directly for \Rd{ROT-BOX} (Lemma~\ref{lem:zchoke}) instead of relying on the reasonableness of that model (Remark~\ref{rem:nonmembers}). The six-column soundness proofs use more of the two rotation models: that a move is legal exactly when its new cells are unfilled (Lemma~\ref{lem:mono}), the predecessors of one $\pJ$ state (Lemma~\ref{lem:sixB}), where a horizontal $\pI$ turns vertical (Lemma~\ref{lem:sixF}), and the pinched-cell lemma for the $\pZ$ and the $\pT$ (Lemma~\ref{lem:pinched}).

\paragraph{Variants (not claimed).} (1) Adding rows below the $3$-row board, each full except one sealed $1\times4$ hole to the right of the earlier ones (ACD's right filler), and one more $\pI$ per row, should give the same result for every $r>3$. (2) Under partial lock out checked after row clears, Lemma~\ref{lem:exactfill} should still hold: before the first $\pI$ a piece covers at most three cells of the top hole and the other holes are sealed, so no lock clears a row. (3) For a rotation model with condition (3) of Breukelaar et al., the free start orientation of the $3$-row play can be replaced by a fixed one, turned high above the board away from the walls. We have not written these out.

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
\item \emph{Two rows for the class.} ACD conjecture that $r^*=2$ \cite[\S8]{acd20}. The companion paper proves it under \Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS}, and under one further member of \Rd{ROT-REAS}, with three constructions, each tied to how its models move pieces \cite{pei26b}. Whether $r^*=2$ for every member of \Rd{ROT-REAS} remains open; the companion paper describes an obstruction to uniform window constructions without row clears \cite[\S7.2]{pei26b}.
\item \emph{Three to five columns.} Our six columns are a corridor (two), a wall with gaps, a shaft (one), a wall, and a column of holes or an alley. In every row of a shaft the scheme needs all six cells, as a hole needs both horizontal neighbours filled. Without holes in the rows of the shafts, rows clear as soon as their corridor cells are filled next to a full bucket, and the player can discard pieces, so the counting fails. A proof with five columns needs another way to keep rows from clearing or an argument that discarding never helps. ACD note that their $8$-column result excludes the width $c=6$ of the variant Tetris Wristwatch \cite[p.~1]{acd20}; our results concern boards with six columns and any number of rows, and we have not studied that variant's other rules.
\item \emph{Six columns, clearing, under \Rd{ROT-BOX}.} The soundness of Theorem~\ref{thm:sixclear} holds under \Rd{ROT-BOX} (Proposition~\ref{prop:sclsound}), but its play turns $\pT_b$ into the notch, and under \Rd{ROT-BOX} the target of $\pT_b$ is not reachable. Is there a $6$-column construction for clearing whose play \Rd{ROT-BOX} allows? Until then $\cC\le7$ is our bound for that model.
\item \emph{Six and seven columns for the class.} The two constructions have opposite gaps. On seven columns the soundness holds for every member of \Rd{ROT-REAS} (Proposition~\ref{prop:colsound}), but the completeness turns $\pL_0$, $\pS$ and $\pL_F$ next to walls, which a member may refuse. On six columns the survival play uses only start orientations, translations and drops (Proposition~\ref{prop:sixcomp}), but the soundness uses the turns of \Rd{ROT-INST} and \Rd{ROT-BOX}, and the pinched cells of the corridor lemma need not be cut cells (Section~\ref{sec:sixdiff}). Is there a $6$- or $7$-column construction with both properties?
\item \emph{The Super Rotation System.} On seven columns completeness holds (Remark~\ref{rem:srs}), and soundness reduces to one question: can an SRS kick carry a $\pZ$ past a choke $(1,y)$ of the corridor lemma? SRS kicks a $\pZ$ through a one-cell gap on other boards (Remark~\ref{rem:nonmembers}). The configurations of the corridor lemma are finite, so this is a finite check that we have not done. On six columns the survival play is legal under \Rd{ROT-SRS} and the clearing play empties the board under it (Appendix~\ref{app:checks}), but the soundness proofs use Lemmas~\ref{lem:mono} and~\ref{lem:pinched}, which rest on the absence of kicks.
\item \emph{Other readings.} All four theorems use partial lock out and entry from above the board, as ACD's do; Theorem~\ref{thm:six} also uses partial lock out to keep the pit unfilled. If only a piece locked wholly above the board loses, pieces can lock partly above the top row and our exact-fill lemmas fail as stated; with a fixed spawn position at the top of the board, our boards cannot be entered. ACD ask whether $8$-column survival stays hard without partial lock out \cite[\S8]{acd20}; the same question applies here, and so does bounded agility: our $3$-row play moves a piece up to $2a+2$ columns under the roof without dropping.
\end{enumerate}

\appendix

\section{Computer checks}\label{app:checks}
\small

The proof of Theorem~\ref{thm:rows} does not depend on computation. The proof of Theorem~\ref{thm:cols} uses the enumeration in Lemma~\ref{lem:corridor}(c) and the tiling count in Lemma~\ref{lem:top}(i)--(ii); the rest of it has hand proofs. The proofs of Theorems~\ref{thm:six} and~\ref{thm:sixclear} are hand proofs, and the checks for them below confirm their steps. The checks use an implementation of the model of Section~\ref{sec:model} with \Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS} (kick tables of \cite[Tables~1--2]{bdh26}), in which lock placements are computed by breadth-first search over piece states. Each check is a single process of a few seconds and under $40$~MB.

\paragraph{Rotation models.} For \Rd{ROT-SRS}, all $248$ triples (piece, turn, kick test) have $P\cup P'$ $4$-connected. A local enumeration over every move ($\mathsf L$, $\mathsf R$, $\mathsf D$, $\mathsf{CW}$, $\mathsf{CCW}$) of every non-$\pI$ piece in every state labels each cell of $P\cup P'$ as the choke, a cell of the sealed side, or another unfilled cell, under the constraints that every board imposes, and looks for a move from a state meeting the sealed side at most on the choke's line to one meeting it elsewhere. For \Rd{ROT-INST} it finds none ($120$ moves; $380$ labellings for vertical and $440$ for horizontal passage); since entry states meet no sealed side, \Rd{ROT-INST} satisfies \Rd{SQ-REACH} on every board. For \Rd{ROT-BOX} it finds exactly the turns of Remark~\ref{rem:nonmembers}, whose configurations were replayed under all three models.

\paragraph{Three rows.} (i) Lemmas~\ref{lem:farend}--\ref{lem:roofstep}: the pieces that can cover the far-end cell are the $\pJ$ of the lemma and an $\pI$; on a window of nine columns with no $\pJ$ and at most one $\pL$, the piece covering $(f,\bt)$ is always the $\pO$. (ii) Lemma~\ref{lem:endregion}: the fill orders of the end region by admissible placements over $\{\pO,\pL\}^*\pT^*$ with at most one $\pL$ are exactly $\pO\pL\pT\pT$, also without condition (c) and with $\mathsf L$, $\mathsf R$, $\mathsf D$ only; there is none over $\pO^*\pT^*$. (iii) Lemma~\ref{lem:bucketword}, $a=1,\dots,5$: the admissible fill words of $B(a)$ over $\{\pJ,\pO,\pL\}^*\pT^*$ with at most one $\pJ$ and one $\pL$ are exactly $\pJ\,\pO^a\,\pL\,\pT\,\pT$, and there is none without $\pJ$ or without $\pL$. With more $\pJ$'s, $B(1)$ also has the words $\pJ\pJ\pL\pT\pT$ and $\pJ\pJ\pO\pT\pT$, which is why the counting is needed. (iv) Lemma~\ref{lem:rowcomp}: the intended fill of $B(a)$, $a\le5$, uses only $\mathsf L$, $\mathsf R$, $\mathsf D$, and the whole play of the yes-instance $(1,2,3,2,2,2)$, $T=6$ ($96\times3$ board, $39$ pieces) ends with an empty board under all three models. (v) For nine instances, an exhaustive search over all admissible plays before the first $\pI$ agrees with a 3-Partition solver (four yes, five no). Two no-instances have $s=3$, $(1,1,1,1,2,3,3,3,3)$ and $(1,1,1,1,1,3,3,3,4)$ with $T=6$; each has a triple summing to $T$ but no solution, so they exercise Lemma~\ref{lem:windows} (for $s=2$ the complement of a good triple is good).

\paragraph{Seven columns.} (i) Lemma~\ref{lem:zchoke}(i)--(ii): the local enumeration above, for the $\pZ$ with the invariant ``no cell in $R$'', finds no violation for \Rd{ROT-INST} or \Rd{ROT-BOX} ($20$ moves and $64$ labellings each). With the weaker invariant ``cells in $R$ only in the column of $z$'' it finds none for \Rd{ROT-INST} over all non-$\pI$ pieces and exactly two for \Rd{ROT-BOX}, both turns of the $\pL$. (ii) Lemma~\ref{lem:corridor}(c): the abstract junction consists of the slot and the top of a bucket, three virtual shaft rows below them (unfilled for connectivity, able to support), and the corridor from row $e-8$ to $e+9$. Bucket states are generated by adding $\pJ$, $\pO$, $\pL$, $\pS$ placements in any order and number whose cells are unfilled, joined to the gap and supported; for each of the $1889$ states, every placement with a corridor cell that rests on a filled cell outside the corridor is classified by a search for paths from the corridor above it to the corridor below it, and every cell through which all such paths pass is checked to be of the form $(1,y)$ with $(2,y)$ in the placement. The exact enumerations for $a=1,2,3$ have $1299$, $4818$ and $17\,873$ reachable bucket states and give $4455/5553$, $6725/8386$, $6725/8386$ cut/choke outcomes. (iii) Lemma~\ref{lem:top}(i)--(ii) is an enumeration of tilings: $R$ has three tilings by $\pO,\pL,\pS$, with ($\#\pO,\#\pL$) $=(1,2)$ once and $(2,2)$ twice, and $E$ has three, with $(0,2)$ once and $(1,2)$ twice; the only order with one $\pO$ in which each placement is joined to the corridor and supported is $\pO,\pL,\pS,\pL$, as in~(iii). Tiling enumerations also confirm the hand case analyses of Lemmas~\ref{lem:corrbottom} and~\ref{lem:shaftstep}. (iv) Proposition~\ref{prop:colcomp}: the moves of Table~\ref{tab:maneuvers}, replayed move by move under \Rd{ROT-INST} and \Rd{ROT-BOX} on five instances ($s=1$ and $s=2$, boards $7\times40$ to $7\times88$), reach every intended placement and end with an empty board. (v) Remark~\ref{rem:srs}: the intended placements of the instance $(1,2,1)$, $T=4$ ($7\times40$, $46$ pieces) and of three instances with $s=2$ ($86$ or $96$ pieces) are reachable under all three models, and the board ends empty in all twelve runs; the $162$ breadth-first paths of $\pL_0$, $\pS$, $\pL_F$ stay in the corridor, above the board or in their bucket's slot and top, each of their $162$ failed SRS kick tests meets one of the permanently filled cells $(0,e+4)$, $(3,e+5)$, $(4,e+5)$, $(3,H-2)$, $(3,H-1)$, and the other $224$ placements are reachable by $\mathsf L$, $\mathsf R$, $\mathsf D$ alone. (vi) An exhaustive search over the plays of phases~1--2 inside the buckets agrees with a 3-Partition solver on six instances with $s=2$.

\paragraph{Six columns.} The checks for Sections~\ref{sec:six} and~\ref{sec:sixclear} use the implementation above for shapes, moves, reachability and row clears. The boards, the intended plays and the predicates were written twice, separately, from the text of these sections, and the checks run with both versions agree; each check is a single process of under a minute. Several checks come with controls, inputs on which the property tested is false, to show that the check can fail.

\emph{Survival, $G_6(P)$.} (i) Proposition~\ref{prop:sixcomp}: the intended play for $(2,2,2)$, $T=6$ ($6\times56$ board, $43$ pieces), and for $(3,2,2,3,2,2)$ and $(2,3,2,2,2,3)$ with $T=7$ ($87$ pieces) and $(2,4,2,3,3,2)$ with $T=8$ ($93$ pieces), places every piece under \Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS}, with no row clear and only the holes and the pit unfilled at the end; a search with $\mathsf L$, $\mathsf R$, $\mathsf D$ alone reaches every intended placement. (ii) Lemma~\ref{lem:pinched}: a local enumeration over every state of the piece and every move labels each cell of $P\cup P'$ as pinched, in $R$, or other, under the constraints of the lemma, and looks for a move from a state with no cell in $R$ to one with a cell in $R$. It finds none for the $\pZ$ ($68$ labellings under each model) and none for the $\pT$ ($104$ labellings under \Rd{ROT-INST}, $80$ under \Rd{ROT-BOX}). Control: it finds such moves for the $\pJ$ and the $\pL$, by the partial passage of Section~\ref{sec:rot}. A second test, in closure form, asks for a nonempty set $Q$ of cells of $P'\setminus P$ whose other neighbours in $P\cup P'$ all can be pinched; it finds none for the $\pZ$, $\pT$, $\pS$ and $\pO$ and finds some for the $\pJ$ ($1$ under \Rd{ROT-INST}, $2$ under \Rd{ROT-BOX}), the $\pL$ ($1$, $2$) and the $\pI$ ($6$, $6$). On $1500$ random boards per model ($4$ to $6$ columns, $5$ to $8$ rows, $R$ the union of the components of unpinched unfilled cells without a top-row cell) no reachable $\pZ$ state meets $R$, while reachable states of the $\pI$, $\pJ$ and $\pL$ meet it on hundreds of boards; on $700$ further random boards per model ($4$ to $7$ columns, $5$ to $9$ rows) neither the $\pZ$ nor the $\pT$ meets $R$. (iii) Lemma~\ref{lem:sixB}: on the initial boards for $(2,2,2)$ and $(2,5,3)$ the only states of pieces other than $\pI$ on unfilled cells that meet the $\pI$-only cells are the $\pJ$'s of the proof, one per bucket, and no move under either model enters them; for $(2,2,2)$, $(2,5,3)$ and $(3,2,4)$ a breadth-first search finds no reachable state of $\pO$, $\pJ$, $\pL$, $\pS$, $\pZ$ or $\pT$ that meets them. Control: with shafts two cells wide, an $\pO$ and a $\pJ$ reach every $\pI$-only cell of the first bucket. (iv) Lemma~\ref{lem:sixC}: the placements in $K$ that contain $(1,1)$ are the $\pZ$, $\pI$, $\pJ$ and $\pT$ of the proof. (v) Lemma~\ref{lem:sixD}: for $(2,2,2)$, $(2,5,3)$ and $(3,2,4)$ under both models, every state of an $\pO$ or a $\pJ$ that is reachable on the initial board (by Lemma~\ref{lem:mono}, a superset of what is reachable before the first piece in $K$), lies in the board, meets $K$, misses $(1,1)$ and $(2,2)$, and has a filled cell or a bucket cell below it ($100$ states per instance and model) has a row $y\ge3$ whose unfilled cells are all pinched after it; the set $R$ from $(1,1)$ on the initial board with this piece added has no cell in row $H$; and no $\pZ$ state meeting $(1,1)$ is reachable on that board. Controls: with no piece added, $R$ meets row $H$ and a $\pZ$ reaches $(1,1)$; and $15$ states per instance without a filled or bucket cell below them leave $R$ open to row $H$. (vi) Lemmas~\ref{lem:sixE} and~\ref{lem:sixF}: for $a=2,\dots,5$ a bucket has exactly three tilings by $\pO$, $\pI$, $\pJ$, with the top room tiled by two $\pO$'s, two $\pI$'s or $\pJ_1,\pJ_2$; vertical $\pI$ states meet a shaft only while the top room is open ($20$ states), none once it is filled or once only $(3,g)$ and $(4,g)$ are filled; and on a board with one bucket ($a=2,3,4$) the only moves that keep the bucket fillable follow the order $\pO$, $\pI^a$, $\pJ_1$, $\pJ_2$, apart from an $\pO$ or an $\pI$ in the top room after a full shaft, which the counts of Lemmas~\ref{lem:sixB} and~\ref{lem:sixE} exclude. (vii) End to end: a dynamic programme over automata for single buckets, built from the lock placements of the implementation and using none of the bucket lemmas, agrees with a 3-Partition solver on eight instances with $s=2$ ($T=7,8$; three no-instances), under both models.

\emph{Clearing, $G_6'(P)$.} (i) Proposition~\ref{prop:sclcomp}: under \Rd{ROT-INST} the intended play for $(2,2,2)$ ($6\times58$ board, $59$ pieces) empties the board, with the first row clear at the key, the $45$th piece; so does the play for $(3,2,2,3,2,2)$ and $(2,3,2,2,2,3)$ ($H=110$, $115$ pieces). The same holds under \Rd{ROT-SRS}. Under \Rd{ROT-BOX} the play fails at $\pT_b$, whose target is not reachable. With $\mathsf L$, $\mathsf R$, $\mathsf D$ alone, $\pT_b$ is the only piece that does not reach its target; under \Rd{ROT-INST} it gets there by four drops and a counterclockwise turn, and with the notch filled no $\pT$ state meets the notch. After the intended phase~1 for $(2,2,2)$, an exhaustive search over the rest of the sequence finds exactly one play that empties the board under \Rd{ROT-INST} and none under \Rd{ROT-BOX}. (ii) Lemmas~\ref{lem:lockK} and~\ref{lem:sclA}(i): on the initial board and on the board just before the key, under all three models, the only lock placement inside the board of any piece that meets $\Lambda$ or the alley is the $\pL$ on $\Lambda$, and on boards sampled before the key no reachable state of any piece meets the alley; after the key an $\pI$ reaches every alley cell. Controls: making $(5,H-1)$, $(3,H)$, $(4,H-2)$ or the lid unfilled admits lock placements of other pieces meeting $\Lambda$ ($\pO$, $\pT$, $\pS$; $\pI$, $\pT$, $\pJ$, $\pL$; $\pJ$; and $\pI$, $\pJ$, $\pL$). (iii) The checks (iii), (iv) and (vii) for $G_6(P)$ and its tiling count (vi), rerun on these boards, give the same results. (iv) Lemma~\ref{lem:sclD}: check (v) above, for $(2,2,2)$, $(2,5,3)$, $(3,2,4)$ and $(3,2,2,3,2,2)$ under both models ($101$ states for each instance with $s=1$, $200$ for $s=2$), finds in every case the row $y$ of the proof, with $6\le y\le H-2$ and all its unfilled cells pinched, $R$ without a cell in row $H$, and no reachable $\pZ$ or $\pT$ state meeting $(1,1)$; controls as in~(v), for the $\pZ$ and the $\pT$. (v) Random plays, and random deviations from the intended play (about $1500$ placements in all), give no row clear before the key and no piece on $\Lambda$ or in the alley before it.

\end{document}